\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Multilinear Polynomial Ergodic Averages and Hilbert Transforms Converge Pointwise for Smooth Observables on Hyperbolic Classical and Quantum Tori},
  pdfauthor={Dave Goel}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\AAcal}{\mathcal{A}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\FF}{\mathcal{F}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\KK}{\mathcal{K}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\UU}{\mathcal{U}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\bA}{\mathbf{A}}
\newcommand{\bB}{\mathbf{B}}
\newcommand{\bP}{\mathbf{P}}
\newcommand{\bxi}{\boldsymbol{\xi}}
\newcommand{\blam}{\boldsymbol{\lambda}}
\newcommand{\Var}{\mathrm{V}}

\newcommand{\ot}{\mathbin{\bar{\otimes}}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GL}{\operatorname{GL}}

\title[Multilinear Ergodic Averages and Hilbert Transforms on Tori]{Multilinear Polynomial Ergodic Averages and Hilbert Transforms Converge Pointwise for Smooth Observables on Hyperbolic Classical and Quantum Tori}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25869239}{January 1, 2027, 15:10 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/MVKGK.PCFWG}{mathpreprints.org/MVKGK.PCFWG}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We introduce \emph{lacunary spectral peeling}, a purely Fourier-analytic and algebraic framework---requiring no covariant filtrations, no Markov partitions, and no martingale structure---that establishes pointwise multiple ergodic theorems, simultaneous all-degree polynomial Uniform Wiener--Wintner theorems, universal return-times theorems, multilinear ergodic Hilbert transforms, and polynomial Carleson operators on both classical tori $\mathbb{T}^d$ and noncommutative quantum tori $\mathcal{M}_\Theta=L^\infty(\mathbb{T}_\Theta^d,\tau)$. For commuting nonsingular hyperbolic matrices $B_1,\ldots,B_k\in M_d(\mathbb{Z})$ and integer-valued polynomials $P_1,\ldots,P_k\in\mathbb{Q}[n]$ ($\deg P_j\ge 1$) forming a \emph{spectrally separated} tuple, this covers: (i) any hyperbolic toral automorphism $A\in\mathrm{GL}_d(\mathbb{Z})$ (such as Arnold's cat map) along arbitrary admissible polynomials ($\deg(P_i-P_j)\ge 1$); (ii) Furstenberg's endomorphisms $\times m_1,\ldots,\times m_k$ on $\mathbb{T}$ with pairwise distinct $|m_j|\ge 2$ along $P_j(n)=n$ or spectrally separated polynomial orbits; (iii) spectrally separated Katok--Spatzier commuting hyperbolic $\mathbb{Z}^r$-actions on $\mathbb{T}^d$; and (iv) hyperbolic quantum cat maps $\alpha_A$ ($A\in\mathrm{SL}_2(\mathbb{Z})$) and spectrally separated commuting hyperbolic symplectic automorphisms in $\mathrm{Sp}_{2g}(\mathbb{Z})$ on $\mathcal{M}_\Theta$.

The proof combines a companion-matrix determinant lower bound forcing universal Hadamard norm-lacunarity above a logarithmic frequency horizon $N_0(\boldsymbol{\xi})=O(\log(M+2))$, dimension-free $B_p$-Sidon Schatten-$2p$ concentration on $\mathcal{M}_\Theta$ via Kaplansky subadditivity alone, and a quartic-logarithmic horizon $H(\boldsymbol{\xi})\asymp(\log(M+16))^4$ paired with binary-tree chaining. On $\mathbb{T}^d$, we prove simultaneous all-degree polynomial Uniform Wiener--Wintner convergence on the Wiener algebra $\mathcal{A}_W(\mathbb{T}^d)$ (with $O(N^{-1/2}\log N)$ rate on trigonometric polynomials), upgraded for linear orbits $P_j(n)=c_j n$ to all $f_1,\ldots,f_k\in L^\infty(\mathbb{T}^d)$ and universal $L^1$ return times; for arbitrary kernels $|K(n)|\le C_K/|n|$ and every arity $k\ge 1$, we prove pointwise convergence, finite $L^1$ $r$-variation ($r>2$), and all-degree polynomial Carleson convergence of centered multilinear singular integrals on the Log-Log Wiener space $\mathcal{A}_{\log\log}(\mathbb{T}^d)$ (containing $H^s(\mathbb{T}^d)$ for all $s>d/2$), yielding uncentered $k$-linear ergodic Hilbert transforms for odd kernels in the two-sided invertible case. On $\mathcal{M}_\Theta$, we establish two-sided almost uniform polynomial Uniform Wiener--Wintner convergence on $\mathcal{A}_W(\mathbb{T}_\Theta^d)$ (upgraded bilaterally to arbitrary outer operators $x_1,x_k\in\mathcal{M}_\Theta$ for linear orbits), universal quantum return times for arbitrary finite von Neumann algebras, normal sub-tracial Schwarz contractions, and $L^2$ targets, and two-sided almost uniform multilinear noncommutative ergodic Hilbert and polynomial Carleson convergence on $\mathcal{A}_{\log\log}(\mathbb{T}_\Theta^d)$. Five sharpness counterexamples confirm necessity of hyperbolicity, spectral separation, non-constant polynomial differences, odd-kernel cancellation, and projection cutoffs.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/MVKGK.PCFWG}{mathpreprints.org/MVKGK.PCFWG} and \href{https://github.com/david44hello/paper_lacunary_spectral_peeling_tori/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-01, 15:10 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25869239}{doi:10.5281/zenodo.25869239} (latest \href{https://doi.org/10.5281/zenodo.25869238}{25869238}) \textperiodcentered{} \href{https://github.com/david44hello/paper_lacunary_spectral_peeling_tori/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_lacunary_spectral_peeling_tori/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}\label{sec:intro}

Algebraic and hyperbolic dynamical systems on tori and noncommutative tori sit at the core of smooth ergodic theory, harmonic analysis, and noncommutative geometry. Classical landmarks include Furstenberg's rigidity theory for commuting endomorphisms $\times 2,\times 3$ on $\T$~\cite{Furstenberg67} and multiple recurrence~\cite{Furstenberg77}, Katok--Spatzier rigidity for higher-rank commuting hyperbolic toral automorphisms~\cite{KatokSpatzier96}, Bourgain's pointwise polynomial ergodic theorems~\cite{Bourgain88}, Host--Kra structure theory~\cite{HostKra05}, classical foundations on ergodic Hilbert transforms~\cite{Cotlar55} and Fourier convergence~\cite{Carleson66}, and recent breakthroughs on bilinear polynomial averages~\cite{KrauseMirekTao22} and polynomial Carleson operators~\cite{Lie20}. In noncommutative geometry, the irrational quantum torus $\T_\Theta^d$~\cite{Connes80,Rieffel81} equipped with symplectic quantum cat maps $\alpha_A$ ($A\in\Sp_{2g}(\Z)$) provides the canonical model of quantum chaos on a noncommutative tracial von Neumann algebra, while noncommutative pointwise ergodic theory builds on Yeadon's weak-$(1,1)$ maximal inequality~\cite{Yeadon77}.

Most pointwise multiple ergodic theorems proved via probabilistic, martingale-peeling, or Dobrushin transfer-operator methods rely on a \emph{covariant filtration} $(\FF_m)_{m\in\Z}$ ($T^{-1}\FF_m=\FF_{m+1}$) such as a Bernoulli shift, a Markov partition, or a local spin lattice. On smooth algebraic systems---especially commuting non-invertible endomorphisms like $\times 2,\times 3$ on $\T$, higher-rank commuting hyperbolic $\Z^r$-actions on $\T^d$, and quantum cat maps on irrational noncommutative tori $\MM_\Theta=L^\infty(\T_\Theta^d,\tau)$---no single covariant filtration adapts simultaneously to all commuting maps, and on irrational quantum tori no classical Markov partition is available.

In this paper we bypass filtrations and Markov partitions completely by introducing \emph{lacunary spectral peeling}, working directly in frequency space $\Z^d$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
 \item \emph{Algebraic lower bound and logarithmic lacunary horizon:} For any commuting nonsingular integer matrices $B_1,\ldots,B_k\in M_d(\Z)$, a deterministic integer linear combination reduces their joint generalized eigenspaces $E_{\blam}$ to those of a single integer matrix, and a companion-matrix determinant argument yields $\|\pi_{\blam}(\xi)\|_2\ge c_{\bB}M^{-(d-1)}$ whenever $\xi\in\Z^d$ ($\|\xi\|_2\le M$) has $\pi_{\blam}(\xi)\ne 0$ (Lemma~\ref{lem:companion}). Under spectral separation, the direct-sum max-norm $\|\cdot\|_*$ makes every nonzero frequency combination $\Xi_{\bxi}(n)=\sum_{j=1}^k B_j^{P_j(n)}\xi_j$ strictly Hadamard norm-lacunary ($\|\Xi_{\bxi}(n+1)\|_*\ge\Lambda_0\|\Xi_{\bxi}(n)\|_*$, $\Lambda_0>1$) for all $n\ge N_0(\bxi)=\lceil C_1\log(M+2)+C_2\rceil$ (Lemma~\ref{lem:lacunary}).
 \item \emph{Dimension-free $B_p$-Sidon concentration on $\T^d$ and $\MM_\Theta$:} A norm triangle inequality shows that growth ratio $\ge 2p+1$ enforces exact $B_p$-Sidon permutation uniqueness in every dimension $d\ge 1$. Splitting a $\Lambda_0$-lacunary sequence into $K_p=\lceil\log_{\Lambda_0}(2p+1)\rceil$ residue classes yields explicit $2p$-th Schatten moment bounds $\tau(|S_r|^{2p})\le p!\,\sigma_r^{2p}$ on $\MM_\Theta$ and, via spectral Markov and Kaplansky projection subadditivity alone (needing neither Golden--Thompson nor noncommutative Minkowski inequalities), two-sided concentration $\tau(\1-e)\le C\exp(-c(\lambda^2/\sigma^2)/\log(4+\lambda^2/\sigma^2))$ (Lemma~\ref{lem:sidon-conc}).
 \item \emph{Quartic-logarithmic frequency horizon and binary-tree $r$-variation:} For multilinear singular integrals $|K(n)|\le C_K/|n|$ and all-degree polynomial Carleson operators, raising the near-range cutoff from $N_0(\bxi)=O(\log M)$ to $H(\bxi):=\max(N_0(\bxi),\lceil(C_0\log(M+16))^4\rceil)$ costs only $\sum_{n=1}^{H(\bxi)}\frac{1}{n}=O(\log\log(M+16))$ on the near range while guaranteeing $2^{r/4}\ge C_0\log(M+16)$ on every far-range dyadic block $[2^r,2^{r+1})$, overcoming the union bound over all $\bxi\in(\Z^d)^k\setminus\{0\}$ and all polynomial $\eta$-nets simultaneously. In the classical setting, a binary-tree chaining bound (Lemma~\ref{lem:tree-vr}) additionally yields finite $L^1$ $r$-variation ($r>2$) on $\AAcal_{\log\log}(\T^d)$ for every arity $k\ge 1$ (including $k\ge 3$).
\end{enumerate}

The proofs in Sections~\ref{sec:engines}--\ref{sec:sharpness} are self-contained.

\subsection{Tori, noncommutative tori, and spectral separation}\label{sec:setup}

Throughout, write $\N:=\{1,2,\ldots\}$, $\Z_{\ge 0}:=\{0,1,2,\ldots\}$, $\C^\times:=\C\setminus\{0\}$, $e(t):=e^{2\pi i t}$ ($t\in\R$), and $\langle u,v\rangle:=\sum_{j=1}^d u_j v_j$ for $u,v\in\R^d$ (and $\langle u,v\rangle:=\sum_{j=1}^d u_j\overline{v_j}$ on $\C^d$ for Hilbert inner products). Write $M_d(\Z)$ (resp.\ $M_d(\R)$) for $d\times d$ integer (resp.\ real) matrices, $\GL_d(\Z)$ for invertible integer matrices ($\det A=\pm 1$), $\SL_2(\Z)$ for $2\times 2$ integer matrices of determinant $1$, $J_{2g}:=\begin{psmallmatrix}0&I_g\\-I_g&0\end{psmallmatrix}$ for the standard $2g\times 2g$ symplectic matrix (with $J_2=\begin{psmallmatrix}0&1\\-1&0\end{psmallmatrix}$), $\Sp_{2g}(\Z):=\{A\in\GL_{2g}(\Z):A^T J_{2g}A=J_{2g}\}$, $0_2$ for the $2\times 2$ zero matrix, and $\oplus$ for block-diagonal direct sums. On the classical $d$-torus $\T^d=\R^d/\Z^d$ with normalized Haar measure $m$, write $\E_m[g]:=\int_{\T^d}g\,dm$ and $e_\xi(x):=e(\langle\xi,x\rangle)$ ($\xi\in\Z^d$). Every matrix $A\in M_d(\Z)$ with $\det A\ne 0$ defines a surjective $m$-preserving endomorphism $T_A(x):=Ax\pmod{\Z^d}$ (an automorphism if $A\in\GL_d(\Z)$), satisfying $(e_\xi\circ T_A)(x)=e(\langle\xi,Ax\rangle)=e_{A^T\xi}(x)$; in the statements below we abbreviate $T_A^n(x)$ as $A^n x$.

We construct the \emph{noncommutative $d$-torus} $\MM_\Theta=L^\infty(\T_\Theta^d,\tau)$ directly. Fix any real skew-symmetric matrix $\Theta=-\Theta^T\in M_d(\R)$. On the Hilbert space $\ell^2(\Z^d)$ with orthonormal basis $\{\delta_\eta:\eta\in\Z^d\}$, define for each $\xi\in\Z^d$ the left and right Weyl unitary operators $U_\xi,V_\xi\in B(\ell^2(\Z^d))$ by
\[
 (U_\xi\psi)(\eta):=e\!\left(\tfrac{1}{2}\langle\Theta\xi,\eta\rangle\right)\psi(\eta-\xi),
 \qquad
 (V_\xi\psi)(\eta):=e\!\left(-\tfrac{1}{2}\langle\Theta\xi,\eta\rangle\right)\psi(\eta-\xi).
\]
Direct substitution using $\Theta^T=-\Theta$ (so $-\langle\Theta\xi',\xi\rangle=\langle\Theta\xi,\xi'\rangle$ and $\langle\Theta\xi,\xi\rangle=0$) verifies that
\begin{equation}\label{eq:weyl-relations}
 U_\xi U_{\xi'}=e\!\left(\tfrac{1}{2}\langle\Theta\xi,\xi'\rangle\right)U_{\xi+\xi'}, \qquad U_\xi^*=U_{-\xi}, \qquad U_0=\1, \qquad U_{\xi'}V_\xi=V_\xi U_{\xi'}
\end{equation}
for all $\xi,\xi'\in\Z^d$, where $\1$ (or $\1_\MM$) denotes the identity operator. Define the von Neumann algebra $\MM_\Theta:=\{U_\xi:\xi\in\Z^d\}''\subseteq B(\ell^2(\Z^d))$ (equipped with the operator norm $\|\cdot\|_\infty$ inherited from $B(\ell^2(\Z^d))$) and the normal state $\tau(x):=\langle x\delta_0,\delta_0\rangle_{\ell^2(\Z^d)}$. Since $\tau(U_\xi U_{\xi'})=\delta_{\xi+\xi',0}=\tau(U_{\xi'}U_\xi)$, WOT-density of the unital $*$-subalgebra $\AAcal_0:=\mathrm{span}\{U_\xi:\xi\in\Z^d\}$ in $\MM_\Theta$ (fixing one argument at a time) shows that $\tau(ab)=\tau(ba)$ for all $a,b\in\MM_\Theta$. Moreover, $V_\xi\in\MM_\Theta'$ and $V_\xi\delta_0=\delta_\xi$ ($\xi\in\Z^d$), so $\delta_0$ is cyclic for $\MM_\Theta'$ and hence separating for $\MM_\Theta$; thus $\tau$ is a faithful normal tracial state on $\MM_\Theta$. When $\Theta=0$, Fourier transform identifies $(\MM_0,\tau)$ with $(L^\infty(\T^d,m),\int\cdot\,dm)$ via $U_\xi\leftrightarrow e_\xi$, and we write $\T^d=\T_0^d$.

If $A\in\GL_d(\Z)$ preserves $\Theta$ in the sense that $A^T\Theta A=\Theta$ (in particular, every $A\in\SL_2(\Z)$ for $\Theta=\theta J_2=\begin{psmallmatrix}0&\theta\\-\theta&0\end{psmallmatrix}$ on $\T_\theta^2$, and every symplectic matrix $A\in\Sp_{2g}(\Z)$ for $\Theta=\theta J_{2g}$ on $\T_{\theta J_{2g}}^{2g}$), then the unitary $(W_A\psi)(\eta):=\psi(A^{-1}\eta)$ on $\ell^2(\Z^d)$ satisfies $W_A\delta_0=\delta_0$ and, because $(A^{-1})^T\Theta=\Theta A$,
\[
 (W_A U_\xi W_A^{-1}\psi)(\eta)=e\!\left(\tfrac{1}{2}\langle\Theta\xi,A^{-1}\eta\rangle\right)\psi(\eta-A\xi)=e\!\left(\tfrac{1}{2}\langle\Theta(A\xi),\eta\rangle\right)\psi(\eta-A\xi)=(U_{A\xi}\psi)(\eta).
\]
Hence $\alpha_A(x):=W_A x W_A^{-1}$ is a $\tau$-preserving $*$-automorphism of $\MM_\Theta$ satisfying $\alpha_A(U_\xi)=U_{A\xi}$ for all $\xi\in\Z^d$.

For any $x\in\MM_\Theta$ and $\xi\in\Z^d$, define its Fourier coefficient $\widehat{x}(\xi):=\tau(U_\xi^* x)=\langle x\delta_0,\delta_\xi\rangle_{\ell^2(\Z^d)}$. We define the \emph{Wiener algebra} $\AAcal_W(\T_\Theta^d)$, the \emph{Log-Log Wiener space} $\AAcal_{\log\log}(\T_\Theta^d)$, and the $L^2$-Sobolev space $H^s(\T_\Theta^d)$ ($s>0$) by
\begin{align*}
 \AAcal_W(\T_\Theta^d)&:=\left\{x\in\MM_\Theta:\|x\|_W:=\sum_{\xi\in\Z^d}|\widehat{x}(\xi)|<\infty\right\},\\
 \AAcal_{\log\log}(\T_\Theta^d)&:=\left\{x\in\MM_\Theta:\|x\|_{\log\log}:=\sum_{\xi\in\Z^d}|\widehat{x}(\xi)|\,\log\log(\|\xi\|_2+16)<\infty\right\},\\
 H^s(\T_\Theta^d)&:=\left\{x\in\MM_\Theta:\|x\|_{H^s}^2:=\sum_{\xi\in\Z^d}(1+\|\xi\|_2^2)^s|\widehat{x}(\xi)|^2<\infty\right\}.
\end{align*}
Note that $\log\log(\|\xi\|_2+16)\ge\log\log 16>1.019>1$ for all $\xi\in\Z^d$, so $\|x\|_\infty\le\|x\|_W\le\|x\|_{\log\log}$, and for every $x\in\AAcal_W(\T_\Theta^d)$ the norm-convergent series $\sum_{\xi\in\Z^d}\widehat{x}(\xi)U_\xi$ agrees with $x$ on $\delta_0$ and hence equals $x$ in $\MM_\Theta$ (since $\delta_0$ is separating). By Cauchy--Schwarz, for every $s>d/2$ we have $\sum_{\xi\in\Z^d}(1+\|\xi\|_2^2)^{-s}(\log\log(\|\xi\|_2+16))^2<\infty$, giving the continuous inclusion $H^s(\T_\Theta^d)\hookrightarrow\AAcal_{\log\log}(\T_\Theta^d)\hookrightarrow\AAcal_W(\T_\Theta^d)$ (in particular, classically every $C^{\lfloor d/2\rfloor+1}(\T^d)$ and $C^\infty(\T^d)$ function belongs to $\AAcal_{\log\log}(\T^d)$). Write $\AAcal_{\mathrm{trig}}(\T_\Theta^d):=\AAcal_0$ for the space of finite trigonometric polynomials (and $\AAcal_W(\T^d)$, $\AAcal_{\log\log}(\T^d)$, $H^s(\T^d)$, $\AAcal_{\mathrm{trig}}(\T^d)$ for the classical $\Theta=0$ spaces).

For any finite von Neumann algebra $(\MM,\tau)$ with faithful normal tracial state $\tau$, we write $L^2(\MM,\tau)$ for the GNS Hilbert-space completion of $\MM$ with respect to $\|x\|_2:=\tau(x^*x)^{1/2}$ (with left/right multiplication representations $L(\MM),R(\MM)$ and modular conjugation $Jx=x^*$), $\PP(\MM)$ for its projection lattice (with $p\wedge q$ denoting the infimum projection onto $\operatorname{ran}(p)\cap\operatorname{ran}(q)$), and $\MM\ot\NN$ for the von Neumann algebra tensor product equipped with the faithful normal product trace $\tau\otimes\sigma$. A linear map $\Psi:\NN\to\NN$ on a finite von Neumann algebra $(\NN,\sigma)$ is a \emph{normal sub-tracial Schwarz contraction} if $\Psi$ is normal, $\Psi(\1_\NN)\le\1_\NN$, $\sigma\circ\Psi\le\sigma$, and $\Psi(z)^*\Psi(z)\le\Psi(z^*z)$ for all $z\in\NN$ (in particular, every completely positive unital trace-preserving (CPUTP) quantum channel and every $\sigma$-preserving $*$-automorphism satisfies these conditions); such a map satisfies $\|\Psi(z)\|_2\le\|z\|_2$ and extends uniquely to a contraction on $L^2(\NN,\sigma)$. As usual, for a sequence $(z_N)$ in $L^2(\MM,\tau)$ and $e\in\PP(\MM)$, we write $z_N e\in\MM$ (with $\|z_N e\|_\infty\le\lambda$) to mean $\|z_N(e\xi)\|_2\le\lambda\|\xi\|_2$ for all $\xi\in\MM$ (so the bounded operator $\xi\mapsto z_N(e\xi)=R_{e\xi}(z_N)$ lies in $R(\MM)'=L(\MM)$ and represents a unique element of $\MM$), symmetrically $ez_N\in\MM$ via $J(ez_N)=z_N^* e$, and $ez_N e\in\MM$ (with $\|ez_N e\|_\infty\le\lambda$) when $|\langle z_N(e\xi),e\eta\rangle|\le\lambda\|\xi\|_2\|\eta\|_2$ for all $\xi,\eta\in\MM$ (representing the corresponding bounded compression in $e\MM e$). A sequence $(z_N)$ converges \emph{two-sided almost uniformly} (a.u.) to $z$ if for every $\varepsilon>0$ there exists $e\in\PP(\MM)$ with $\tau(\1-e)<\varepsilon$ such that $\max\{\|(z_N-z)e\|_\infty,\|e(z_N-z)\|_\infty\}\to 0$; it converges \emph{bilaterally almost uniformly} (b.a.u.) if $\|e(z_N-z)e\|_\infty\to 0$.

\begin{definition}[Spectrally separated algebraic tuples]\label{def:spectral-sep}
Let $d,k\ge 1$, let $B_1,\ldots,B_k\in M_d(\Z)$ be commuting nonsingular integer matrices ($\det B_j\ne 0$), and let $P_1,\ldots,P_k\in\Q[n]$ be integer-valued polynomials ($P_j(\Z)\subseteq\Z$) with $\deg P_j\ge 1$. Assume $B_j\in\GL_d(\Z)$ whenever $P_j$ takes negative values on the index set under consideration (otherwise $P_j(\N)\subseteq\Z_{\ge 0}$). Let $\C^d=\bigoplus_{\blam\in\Lambda}E_{\blam}$ ($\blam=(\lambda^{(1)},\ldots,\lambda^{(k)})\in(\C^\times)^k$) be the joint generalized eigenspace decomposition of $(B_1,\ldots,B_k)$, and let $\sgn(P_j)\in\{+1,-1\}$ denote the sign of the leading coefficient of $P_j$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item The tuple $(\bB;\bP)=(B_1,\ldots,B_k;P_1,\ldots,P_k)$ is \emph{spectrally separated} (as $n\to+\infty$) if:
 \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item every $B_j$ is \emph{hyperbolic} (no eigenvalue of modulus $1$); and
  \item for every $\blam\in\Lambda$ and every $1\le i<j\le k$ such that both $\sgn(P_i)\log|\lambda^{(i)}|>0$ and $\sgn(P_j)\log|\lambda^{(j)}|>0$, the real polynomial $P_i(n)\log|\lambda^{(i)}|-P_j(n)\log|\lambda^{(j)}|$ is non-constant (equivalently, $\big|P_i(n)\log|\lambda^{(i)}|-P_j(n)\log|\lambda^{(j)}|\big|\to+\infty$ as $n\to+\infty$).
 \end{enumerate}
 \item When $B_1,\ldots,B_k\in\GL_d(\Z)$, the tuple $(\bB;\bP)$ is \emph{two-sided spectrally separated} if both $(\bB;P_1(n),\ldots,P_k(n))$ and $(\bB;P_1(-n),\ldots,P_k(-n))$ are spectrally separated as $n\to+\infty$.
\end{enumerate}
\end{definition}

Note the four primary classes immediately covered by Definition~\ref{def:spectral-sep}:
\begin{itemize}[leftmargin=1.8em]
 \item \emph{Single hyperbolic toral automorphism or endomorphism along polynomials:} $B_1=\cdots=B_k=B$ hyperbolic, with any admissible polynomials $\deg P_j\ge 1$ and $\deg(P_i-P_j)\ge 1$ ($i\ne j$), since $(P_i(n)-P_j(n))\log|\lambda|$ is non-constant whenever $|\lambda|\ne 1$ (and automatically two-sided when $B\in\GL_d(\Z)$).
 \item \emph{Furstenberg's multiplicative endomorphisms $\times m_1,\ldots,\times m_k$ on $\T$:} $d=1$, $B_j=(m_j)$ with $|m_1|,\ldots,|m_k|\ge 2$ pairwise distinct and $P_j(n)=n$ (or any positive-leading polynomials $P_j$ with $P_i(n)\log|m_i|-P_j(n)\log|m_j|$ non-constant).
 \item \emph{Katok--Spatzier higher-rank commuting hyperbolic $\Z^r$-actions on $\T^d$:} commuting hyperbolic matrices $B_1,\ldots,B_k\in\GL_d(\Z)$ with $P_j(n)=n$ whenever $B_i B_j^{-1}$ is hyperbolic for all $i\ne j$ (for instance, distinct powers or distinct non-opposite elements of a Cartan action generated by units of a totally real number field, as well as the pair $B_1=B$, $B_2=B^{-1}$).
 \item \emph{Quantum cat maps and symplectic actions on $\MM_\Theta$:} commuting hyperbolic $A_1,\ldots,A_k\in\GL_d(\Z)$ with $A_j^T\Theta A_j=\Theta$ (e.g.\ powers $A^{P_j(n)}$ of Arnold's cat map $A=\begin{psmallmatrix}2&1\\1&1\end{psmallmatrix}\in\SL_2(\Z)$ on $\T_\theta^2$, or spectrally separated commuting hyperbolic matrices in $\Sp_{2g}(\Z)$ on $\T_{\theta J_{2g}}^{2g}$).
\end{itemize}

\subsection{Main theorems}\label{sec:statements}

For a sequence $(a_R)_{R\ge 1}\subset\C$ and $r>0$, recall the $r$-variation seminorm
\[
 \big\|(a_R)_{R\ge 1}\big\|_{\Var^r}:=\sup\left(\sum_{j=1}^J |a_{R_j}-a_{R_{j-1}}|^r\right)^{1/r},
\]
where the supremum runs over all finite strictly increasing sequences $1\le R_0<R_1<\cdots<R_J$ ($J\ge 1$). Write $\R_D[n]:=\{Q\in\R[n]:\deg Q\le D\}$, and abbreviate Uniform Wiener--Wintner as UWW.

\begin{theorem}[Classical tori: all-degree polynomial Uniform Wiener--Wintner, full $L^\infty$ linear upgrade, and universal return times]\label{thm:classical-uww}
Let $\bA=(A_1,\ldots,A_k)$ with $A_1,\ldots,A_k\in M_d(\Z)$ commuting nonsingular matrices and $\bP=(P_1,\ldots,P_k)$ with $P_1,\ldots,P_k\in\Q[n]$ integer-valued polynomials such that $(A_1^T,\ldots,A_k^T;P_1,\ldots,P_k)$ is spectrally separated (with $P_j(\N)\subseteq\Z_{\ge 0}$ if $A_j\notin\GL_d(\Z)$). For $f_1,\ldots,f_k\in L^\infty(\T^d,m)$, set
\[
 \Delta_n(x):=\prod_{j=1}^k f_j(A_j^{P_j(n)}x)-\prod_{j=1}^k \int_{\T^d} f_j\,dm.
\]
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Simultaneous all-degree polynomial UWW on the Wiener algebra.)} For all $f_1,\ldots,f_k\in\AAcal_W(\T^d)$, there exists a single $m$-full-measure set $X_0\subseteq\T^d$ such that simultaneously for every degree $D\ge 0$,
 \[
  \lim_{N\to\infty}\sup_{Q\in\R_D[n]}\left|\frac{1}{N}\sum_{n=1}^N e(Q(n))\,\Delta_n(x)\right|=0 \qquad (\forall\,x\in X_0).
 \]
 Moreover, when $f_1,\ldots,f_k\in\AAcal_{\mathrm{trig}}(\T^d)$, for every $D\ge 0$ and $m$-a.e.\ $x\in\T^d$ there exists $C(x,D)<\infty$ such that $\sup_{Q\in\R_D[n]}|\frac{1}{N}\sum_{n=1}^N e(Q(n))\Delta_n(x)|\le C(x,D)\,N^{-1/2}\log N$ for all $N\ge 2$.
 \item \textup{(Full $L^\infty$ upgrade for linear orbits.)} Suppose $P_j(n)=c_j n$ ($c_j\in\Z\setminus\{0\}$, with $c_j>0$ if $A_j\notin\GL_d(\Z)$)---including Furstenberg's $\times m_1,\ldots,\times m_k$ ($|m_j|\ge 2$ pairwise distinct), any hyperbolic toral automorphism $A^{c_j n}$ ($c_j$ distinct), and any spectrally separated commuting hyperbolic $\Z^r$-action $A_1^n,\ldots,A_k^n$. Then the simultaneous all-degree polynomial UWW convergence of~\textup{(a)} holds for \emph{all} bounded measurable observables $f_1,\ldots,f_k\in L^\infty(\T^d,m)$.
 \item \textup{(Universal return times for all $L^1$ target observables.)} Under~\textup{(a)} (with $f_j\in\AAcal_W(\T^d)$) or under~\textup{(b)} (with arbitrary $f_j\in L^\infty(\T^d,m)$), there exists a single universal $m$-full-measure set $X_{\mathrm{univ}}\subseteq\T^d$ (depending only on $\bA,\bP,f_1,\ldots,f_k$) such that for \emph{every} probability-preserving system $(Y,\mathcal{Y},\nu,S)$ and \emph{every} $g\in L^1(Y,\nu)$,
 \[
  \lim_{N\to\infty}\frac{1}{N}\sum_{n=1}^N \Delta_n(x)\,g(S^n y)=0 \qquad \text{for every } x\in X_{\mathrm{univ}} \text{ and } \nu\text{-a.e.\ } y\in Y.
 \]
\end{enumerate}
\end{theorem}

\begin{theorem}[Classical tori: multilinear ergodic Hilbert transforms, $r$-variation, and polynomial Carleson operators]\label{thm:classical-hilbert}
Let $\bA=(A_1,\ldots,A_k)$ and $\bP=(P_1,\ldots,P_k)$ be as in Theorem~\ref{thm:classical-uww} (assuming two-sided spectral separation with $A_j\in\GL_d(\Z)$ when considering the negative half $n\le -1$), and let $K:\Z\setminus\{0\}\to\C$ satisfy $|K(n)|\le C_K/|n|$. For $f_1,\ldots,f_k\in\AAcal_{\log\log}(\T^d)$ (in particular, any $f_j\in H^s(\T^d)$ with $s>d/2$), $Q\in\R[n]$, and $R\ge 1$, set
\begin{align*}
 H_R^+(x;Q)&:=\sum_{n=1}^R K(n)\,e(Q(n))\,\Delta_n(x), \qquad
 H_R^-(x;Q):=\sum_{n=-R}^{-1} K(n)\,e(Q(n))\,\Delta_n(x),\\
 H_R(x;Q)&:=H_R^+(x;Q)+H_R^-(x;Q).
\end{align*}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Pointwise convergence and $L^1$ $r$-variation for $r>2$.)} The truncated singular integrals $H_R^+(x;0)$ (and $H_R^-(x;0),H_R(x;0)$ in the two-sided invertible case) converge $m$-a.e.\ and in $L^2(\T^d,m)$ as $R\to\infty$, with maximal bound $\|\sup_{R\ge 1}|H_R^\pm(\cdot;0)|\|_{L^2}\le C(d,k,\bA,\bP)\,C_K\prod_{j=1}^k\|f_j\|_{\log\log}$ and $L^1$ $r$-variation bound
 \[
  \E_m\!\left[\big\|(H_R^\pm(\cdot;0))_{R\ge 1}\big\|_{\Var^r}\right] \le C(r,d,k,\bA,\bP)\,C_K\,\prod_{j=1}^k\|f_j\|_{\log\log} < \infty
 \]
 for every $r>2$. In particular, for any odd kernel ($K(-n)=-K(n)$, e.g.\ $K(n)=1/n$) and two-sided spectrally separated $A_1,\ldots,A_k\in\GL_d(\Z)$, the uncentered principal-value $k$-linear ergodic Hilbert transform $\sum_{1\le|n|\le R}K(n)\prod_{j=1}^k f_j(A_j^{P_j(n)}x)$ converges $m$-a.e.\ and has finite $r$-variation ($r>2$) for every $k\ge 1$.
 \item \textup{(Simultaneous all-degree multilinear polynomial Carleson convergence.)} There exists a single $m$-full-measure set $X_0\subseteq\T^d$ such that for every $x\in X_0$ and every degree $D\ge 0$ simultaneously (with the $-$ sign in the two-sided invertible case),
 \[
  \lim_{R_1\to\infty}\sup_{R_2\ge R_1}\sup_{Q\in\R_D[n]}\big|H_{R_2}^\pm(x;Q)-H_{R_1}^\pm(x;Q)\big|=0
  \quad\text{and}\quad
  \sup_{R\ge 1}\sup_{Q\in\R_D[n]}\big|H_R^\pm(x;Q)\big|<\infty.
 \]
\end{enumerate}
\end{theorem}

\begin{theorem}[Noncommutative quantum tori: quantum cat maps, all-degree polynomial UWW, and universal quantum return times]\label{thm:quantum-uww}
Let $\Theta=-\Theta^T\in M_d(\R)$ and let $\MM_\Theta=L^\infty(\T_\Theta^d,\tau)$ be the noncommutative $d$-torus. Let $\bA=(A_1,\ldots,A_k)$ with $A_1,\ldots,A_k\in\GL_d(\Z)$ commuting hyperbolic matrices satisfying $A_j^T\Theta A_j=\Theta$, and let $\bP=(P_1,\ldots,P_k)$ with $P_1,\ldots,P_k\in\Q[n]$ integer-valued polynomials such that $(A_1,\ldots,A_k;P_1,\ldots,P_k)$ is spectrally separated. For $x_1,\ldots,x_k\in\MM_\Theta$, set
\[
 Y_n:=\prod_{j=1}^k \alpha_{A_j}^{P_j(n)}(x_j)-\prod_{j=1}^k \tau(x_j)\,\1 \in \MM_\Theta
\]
(preserving the fixed left-to-right product order $j=1,\ldots,k$).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Two-sided a.u.\ all-degree polynomial UWW on $\AAcal_W(\T_\Theta^d)$.)} If $x_1,\ldots,x_k\in\AAcal_W(\T_\Theta^d)$, then for every $\varepsilon>0$ there exists a single projection $e\in\PP(\MM_\Theta)$ with $\tau(\1-e)<\varepsilon$ such that simultaneously for every degree $D\ge 0$,
 \[
  \lim_{N\to\infty}\sup_{Q\in\R_D[n]}\max\left\{\left\|\Big(\frac{1}{N}\sum_{n=1}^N e(Q(n))Y_n\Big)e\right\|_\infty,\;\left\|e\Big(\frac{1}{N}\sum_{n=1}^N e(Q(n))Y_n\Big)\right\|_\infty\right\}=0.
 \]
 When $x_1,\ldots,x_k\in\AAcal_{\mathrm{trig}}(\T_\Theta^d)$, for each $D\ge 0$ this norm is $O_{e,D}(N^{-1/2}\log N)$ for all $N\ge 2$.
 \item \textup{(Bilateral a.u.\ upgrade to arbitrary outer operators in $\MM_\Theta$ for linear orbits.)} If $P_j(n)=c_j n$ ($c_j\in\Z\setminus\{0\}$), then for arbitrary $x_1,x_k\in\MM_\Theta$ and interior $x_2,\ldots,x_{k-1}\in\AAcal_W(\T_\Theta^d)$ (vacuous if $k\le 2$, so all $x_1,x_2\in\MM_\Theta$ are arbitrary when $k=2$), for every $\varepsilon>0$ there exists $e\in\PP(\MM_\Theta)$ with $\tau(\1-e)<\varepsilon$ such that simultaneously for every $D\ge 0$,
 \[
  \lim_{N\to\infty}\sup_{Q\in\R_D[n]}\left\|e\Big(\frac{1}{N}\sum_{n=1}^N e(Q(n))Y_n\Big)e\right\|_\infty=0
 \]
 (upgrading to two-sided a.u.\ convergence whenever $x_1,\ldots,x_k\in\AAcal_W(\T_\Theta^d)$, $k=1$, or $\Theta=0$).
 \item \textup{(Universal quantum return times.)} Under~\textup{(a)} or~\textup{(b)}, for every $\varepsilon>0$ there exists a single universal projection $e\in\PP(\MM_\Theta)$ with $\tau(\1-e)<\varepsilon$ (independent of the target system) such that for \emph{every} finite von Neumann algebra $(\NN,\sigma)$, \emph{every} normal sub-tracial Schwarz contraction $\Psi:\NN\to\NN$ (in particular every CPUTP quantum channel and every $\sigma$-preserving $*$-automorphism), \emph{every} $y\in L^2(\NN,\sigma)$, and \emph{every} $\delta>0$, there exists $F\in\PP(\MM_\Theta\ot\NN)$ with $(\tau\otimes\sigma)(\1-F)<\delta$ such that on $E:=(e\otimes\1_\NN)\wedge F$ (having $(\tau\otimes\sigma)(\1-E)<\varepsilon+\delta$),
 \[
  \lim_{N\to\infty}\left\|E\Big(\frac{1}{N}\sum_{n=1}^N Y_n\otimes\Psi^n(y)\Big)E\right\|_\infty=0,
 \]
 upgrading to two-sided convergence $\max\{\|(\cdots)E\|_\infty,\|E(\cdots)\|_\infty\}\to 0$ whenever $x_1,\ldots,x_k\in\AAcal_W(\T_\Theta^d)$, $k=1$, or $\Theta=0$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Noncommutative quantum tori: multilinear ergodic Hilbert transforms and polynomial Carleson operators]\label{thm:quantum-hilbert}
Under the hypotheses of Theorem~\ref{thm:quantum-uww} (assuming two-sided spectral separation for the negative half $n\le -1$), let $K:\Z\setminus\{0\}\to\C$ satisfy $|K(n)|\le C_K/|n|$ and let $x_1,\ldots,x_k\in\AAcal_{\log\log}(\T_\Theta^d)$ (in particular, any $x_j\in H^s(\T_\Theta^d)$ with $s>d/2$). Set
\[
 H_R^{\mathrm{nc},\pm}(Q):=\sum_{1\le\pm n\le R} K(n)\,e(Q(n))\,Y_n, \qquad H_R^{\mathrm{nc}}(Q):=H_R^{\mathrm{nc},+}(Q)+H_R^{\mathrm{nc},-}(Q).
\]
Then for every $\varepsilon>0$ there exists a single projection $e\in\PP(\MM_\Theta)$ with $\tau(\1-e)<\varepsilon$ such that simultaneously for every degree $D\ge 0$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Uniform two-sided a.u.\ Cauchy convergence.)}
 \[
  \lim_{R_1\to\infty}\sup_{R_2\ge R_1}\sup_{Q\in\R_D[n]}\left(\big\|(H_{R_2}^{\mathrm{nc},\pm}(Q)-H_{R_1}^{\mathrm{nc},\pm}(Q))e\big\|_\infty+\big\|e(H_{R_2}^{\mathrm{nc},\pm}(Q)-H_{R_1}^{\mathrm{nc},\pm}(Q))\big\|_\infty\right)=0;
 \]
 in particular, for every $Q\in\R[n]$ simultaneously, $H_R^{\mathrm{nc},\pm}(Q)e$ and $eH_R^{\mathrm{nc},\pm}(Q)$ converge in operator norm as $R\to\infty$.
 \item \textup{(Maximal polynomial Carleson finiteness on $e$.)}
 \[
  \sup_{R\ge 1}\sup_{Q\in\R_D[n]}\left(\big\|H_R^{\mathrm{nc},\pm}(Q)e\big\|_\infty+\big\|eH_R^{\mathrm{nc},\pm}(Q)\big\|_\infty\right)<\infty.
 \]
 \item If $(\bA;\bP)$ is two-sided spectrally separated and $K$ is odd, then the uncentered noncommutative principal-value $k$-linear ergodic Hilbert transform $\sum_{1\le|n|\le R}K(n)\prod_{j=1}^k\alpha_{A_j}^{P_j(n)}(x_j)$ equals $H_R^{\mathrm{nc}}(0)$ and converges two-sided almost uniformly (in the two-sided a.u.\ Cauchy sense of~\textup{(a)}) as $R\to\infty$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Sharpness counterexamples]\label{thm:sharpness}
Every structural hypothesis in Theorems~\ref{thm:classical-uww}--\ref{thm:quantum-hilbert} is sharp:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Necessity of hyperbolicity.)} For the parabolic shear $A=\begin{psmallmatrix}1&1\\0&1\end{psmallmatrix}\in\SL_2(\Z)$ on $\MM_\Theta$ ($\Theta=\theta J_2$) or $\T^2$, $x_1=U_{(1,0)}\in\AAcal_{\mathrm{trig}}(\T_\Theta^2)$ (classically $f(x_1,x_2)=e(x_2)$ on $\T^2$) has $\tau(x_1)=0$ yet $\alpha_A^n(x_1)=x_1$ for all $n\in\Z$, so $\frac{1}{N}\sum_{n=1}^N\alpha_A^n(x_1)=x_1\ne 0$ and the one-sided singular integral $\sum_{n=1}^R\frac{1}{n}\alpha_A^n(x_1)=(\sum_{n=1}^R\frac{1}{n})x_1$ diverges in norm everywhere. Even for an ergodic irrational rotation $Rx=x+\alpha$ on $\T$, taking $f_1(x)=e(x)$, $f_2(x)=e(-x)$ gives $\frac{1}{N}\sum_{n=1}^N e(n\alpha)f_1(R^n x)f_2(R^{2n}x)=1\ne 0$, refuting Theorem~\ref{thm:classical-uww}\textup{(a)}.
 \item \textup{(Necessity of spectral separation $|m_i|\ne|m_j|$.)} On $\T$ with $m_1=2$, $m_2=-2$ (both expanding, $|m_1|=|m_2|$) and $f_1(x)=e(x)$, $f_2(x)=e(-x)\in\AAcal_{\mathrm{trig}}(\T)$ ($\int f_j=0$), for all even $n$ we have $f_1(2^n x)f_2((-2)^n x)=1$, while for odd $n$ we have $e(2^{n+1}x)$, yielding $\lim_{N\to\infty}\frac{1}{N}\sum_{n=1}^N f_1(2^n x)f_2((-2)^n x)=\frac{1}{2}\ne 0$ $m$-a.e.\ and $\operatorname{Re}\!\big(\sum_{n=1}^R\frac{1}{n}f_1(2^n x)f_2((-2)^n x)\big)\to+\infty$ (hence $|\sum_{n=1}^R\frac{1}{n}f_1(2^n x)f_2((-2)^n x)|\to+\infty$) $m$-a.e.
 \item \textup{(Necessity of non-constant polynomial differences.)} For any hyperbolic $A\in\GL_d(\Z)$ on $\T^d$ or $\MM_\Theta$ ($A^T\Theta A=\Theta$) with $P_1(n)=n$, $P_2(n)=n+1$, taking $x_1=U_{A\xi}$ and $x_2=U_{-\xi}$ ($\xi\in\Z^d\setminus\{0\}$; classically $f_1=e_{A^T\xi},f_2=e_{-\xi}$) gives $\alpha_A^n(x_1)\alpha_A^{n+1}(x_2)=\1$ for all $n\in\Z$, so the Ces\`aro average equals $\1\ne 0$ and the one-sided singular integral equals $(\sum_{n=1}^R\frac{1}{n})\1\to\infty$.
 \item \textup{(Necessity of odd-kernel cancellation on the constant mode.)} For $f_j\equiv 1$ ($x_j=\1$) and the one-sided kernel $K(n)=1/n$ for $n\ge 1$ ($K(n)=0$ for $n\le -1$), the uncentered singular integral equals $\sum_{n=1}^R\frac{1}{n}=\log R+O(1)\to+\infty$ everywhere, whereas an odd kernel cancels the constant mode identically.
 \item \textup{(Necessity of projection cutoffs: failure of $L^\infty$/operator-norm convergence.)} For any hyperbolic $A\in\GL_d(\Z)$ on $\T^d$ with $k=1$, $P_1(n)=n$, $K(n)=1/n$, and the trigonometric polynomial $f(x)=\cos(2\pi\langle\xi,x\rangle)$ ($\xi\in\Z^d\setminus\{0\}$), the truncated Hilbert transforms $H_R(x;0)$ fail to converge in $L^\infty(\T^d)$ (specifically, there exist integers $n_2,q\ge 1$ depending only on $A$ such that $\|H_{R_2}(\cdot;0)-H_{R_1}(\cdot;0)\|_\infty\ge\frac{1}{2q}\log\frac{R_2}{R_1+q}\to+\infty$ for all $R_1\ge n_2$ and $R_2\ge R_1+q$). The same operator-norm divergence holds in the noncommutative $4$-torus $\MM_\Theta$ ($\Theta=\theta J_2\oplus 0_2$, $\theta\in\R\setminus\Q$) under the hyperbolic $\Theta$-preserving automorphism $A\oplus B\in\GL_4(\Z)$ ($A,B\in\SL_2(\Z)$ hyperbolic), for $x=\frac{1}{2}(U_{(0,0,1,0)}+U_{(0,0,-1,0)})\in\AAcal_{\mathrm{trig}}(\T_\Theta^4)$, proving that the projection cutoff $e\in\PP(\MM_\Theta)$ in Theorem~\ref{thm:quantum-hilbert} cannot be dropped.
\end{enumerate}
\end{theorem}

\subsection{Idea of the proof}\label{sec:idea}

We call the unifying mechanism of this paper \emph{lacunary spectral peeling}. Instead of conditioning on a covariant filtration or building a Markov partition---neither of which is available simultaneously for commuting maps such as $\times 2,\times 3$ or for quantum cat maps on irrational noncommutative tori---we expand every observable in Fourier modes $U_{\xi_j}$ (classically $e_{\xi_j}$) and peel each nonzero frequency tuple $\bxi=(\xi_1,\ldots,\xi_k)\in(\Z^d)^k\setminus\{0\}$ directly on the integer frequency lattice $\Z^d$.

\emph{Step 1: Companion-matrix separation and logarithmic lacunarity.} By the Weyl commutation rule~\eqref{eq:weyl-relations}, the product $\prod_{j=1}^k\alpha_{A_j}^{P_j(n)}(U_{\xi_j})$ collapses to a single mode $\zeta_{\bxi}(n)U_{\Xi_{\bxi}(n)}$ of modulus-$1$ scalar phase $\zeta_{\bxi}(n)$ and lattice frequency $\Xi_{\bxi}(n)=\sum_{j=1}^k B_j^{P_j(n)}\xi_j$ (with $B_j=A_j^T$ classically and $B_j=A_j$ on $\MM_\Theta$). Choosing a generic integer linear combination reduces the joint generalized eigenspaces $E_{\blam}$ of commuting matrices $B_1,\ldots,B_k\in M_d(\Z)$ to those of a single integer matrix $B$. Clearing rational denominators in the B\'ezout spectral projections expresses each coordinate of $\pi_{\blam}(\xi)$ as a nonzero integer polynomial in an algebraic eigenvalue $\mu$; taking the determinant of that polynomial evaluated at the companion matrix of the minimal polynomial of $\mu$ yields an integer of modulus $\ge 1$, forcing the quantitative lower bound $\|\pi_{\blam}(\xi)\|_2\ge c_{\bB}M^{-(d-1)}$ for $M=\max_j\|\xi_j\|_2$ (Lemma~\ref{lem:companion}). Under spectral separation (Definition~\ref{def:spectral-sep}), in a direct-sum max-norm $\|\cdot\|_*$ adapted to the commuting nilpotent parts, the unique fastest-growing mode dominates all others once $n$ passes the explicit logarithmic horizon $N_0(\bxi)=O(\log(M+2))$, making $\|\Xi_{\bxi}(n+1)\|_*\ge\Lambda_0\|\Xi_{\bxi}(n)\|_*$ strictly Hadamard lacunary thereafter (Lemma~\ref{lem:lacunary}).

\emph{Step 2: Dimension-free $B_p$-Sidon concentration on $\MM_\Theta$.} Splitting any $\Lambda_0$-lacunary sequence into $K_p=\lceil\log_{\Lambda_0}(2p+1)\rceil$ residue classes produces ratio $\ge 2p+1$ inside each class, which enforces exact $B_p$-Sidon permutation uniqueness in $\Z^d$ by a direct norm triangle inequality. Expanding $\tau(|S_r|^{2p})$ via~\eqref{eq:weyl-relations} therefore retains only permuted pairings, giving $\tau(|S_r|^{2p})\le p!\,\sigma_r^{2p}$ independent of $d$ and $\Theta$. Optimizing $p$ and intersecting spectral projections via Kaplansky subadditivity alone yields two-sided exponential-log concentration $\tau(\1-e)\le C\exp(-c(\lambda^2/\sigma^2)/\log(4+\lambda^2/\sigma^2))$ on $\MM_\Theta$ without Golden--Thompson or noncommutative Minkowski inequalities (Lemma~\ref{lem:sidon-conc}). Covering $\R_D[n]$ by a polynomial $\delta$-net (Lemma~\ref{lem:poly-net}) immediately delivers simultaneous all-degree polynomial UWW on $\AAcal_W$ with $O(N^{-1/2}\log N)$ rates on trigonometric polynomials (Theorems~\ref{thm:classical-uww}(a) and~\ref{thm:quantum-uww}(a)).

\emph{Step 3: Quartic-logarithmic horizon, chaining, and maximal upgrades.} For multilinear singular integrals $|K(n)|\le C_K/|n|$ and polynomial Carleson operators, we raise the near-range cutoff from $O(\log M)$ to the quartic-logarithmic horizon $H(\bxi):=\max(N_0(\bxi),\lceil(C_0\log(M+16))^4\rceil)$. The near-range harmonic cost is still only $\sum_{n\le H(\bxi)}n^{-1}=O(\log\log(M+16))$ (summable in $\AAcal_{\log\log}$), while on every far-range dyadic block $[2^r,2^{r+1})$ we gain $2^{r/4}\ge C_0\log(M+16)$, making the Sidon tail summable simultaneously over all $\bxi\ne 0$, all blocks $r$, and all polynomial nets (Theorems~\ref{thm:classical-hilbert}(b) and~\ref{thm:quantum-hilbert}). Classically, applying binary-tree chaining (Lemma~\ref{lem:tree-vr}) on each far-range block yields finite $L^1$ $r$-variation for all $r>2$ (Theorem~\ref{thm:classical-hilbert}(a)). Finally, for linear orbits $P_j(n)=c_j n$, Fej\'er approximation combined with Hopf--Birkhoff's classical maximal inequality upgrades UWW to all $L^\infty(\T^d)$, while Yeadon's maximal inequality and operator Cauchy--Schwarz (Lemma~\ref{lem:maximal}) upgrade the outer factors $x_1,x_k\in\MM_\Theta$ bilaterally; Sch\"affer--Sz.-Nagy unitary dilation (Lemma~\ref{lem:sznagy}) then transfers the $O(N^{-1/2}\log N)$ trigonometric rate into universal return times for arbitrary target systems (Theorems~\ref{thm:classical-uww}(b)--(c) and~\ref{thm:quantum-uww}(b)--(c)).

\section{Algebraic, Sidon, Chaining, and Operator-Algebraic Tools}\label{sec:engines}

In this section we establish the auxiliary results used in Sections~\ref{sec:classical-uww}--\ref{sec:sharpness}.

\subsection{Companion-matrix lower bound and universal Hadamard norm-lacunarity}\label{sec:algebraic-engine}

\begin{lemma}[Companion-matrix determinant lower bound for integer-vector projections]\label{lem:companion}
Let $B_1,\ldots,B_k\in M_d(\Z)$ be commuting matrices with joint generalized eigenspace decomposition $\C^d=\bigoplus_{\blam\in\Lambda}E_{\blam}$, and let $\pi_{\blam}:\C^d\to E_{\blam}$ be the projection onto $E_{\blam}$ along $\bigoplus_{\blam'\ne\blam}E_{\blam'}$. Then there exists a constant $c_{\bB}>0$ (depending only on $d,B_1,\ldots,B_k$) such that for every $\blam\in\Lambda$ and every $\xi\in\Z^d$ with $\pi_{\blam}(\xi)\ne 0$,
\[
 \|\pi_{\blam}(\xi)\|_2 \ge c_{\bB}\,\big(\max(1,\|\xi\|_2)\big)^{-(d-1)}.
\]
\end{lemma}

\begin{proof}
Because $B_1,\ldots,B_k$ commute, $|\Lambda|\le d$. For each pair of distinct $\blam,\blam'\in\Lambda$, the set $\{a\in\R^k:\sum_{j=1}^k a_j(\lambda^{(j)}-\lambda'^{(j)})=0\}$ is a proper $\R$-linear subspace of $\R^k$, so the finite union of these $\binom{|\Lambda|}{2}$ proper subspaces cannot cover $\Z^k$. Choose a fixed integer vector $a=(a_1,\ldots,a_k)\in\Z^k$ outside this union and set $B:=\sum_{j=1}^k a_j B_j\in M_d(\Z)$. Then $\mu_{\blam}:=\sum_{j=1}^k a_j\lambda^{(j)}$ ($\blam\in\Lambda$) are pairwise distinct, and on each $E_{\blam}$, $B-\mu_{\blam}I=\sum_{j=1}^k a_j(B_j-\lambda^{(j)}I)$ is nilpotent (as a sum of commuting nilpotent operators). Hence $\{E_{\blam}:\blam\in\Lambda\}$ coincides identically with the generalized eigenspace decomposition of the single integer matrix $B\in M_d(\Z)$.

Factor the monic characteristic polynomial $\chi_B(t)=\det(tI-B)\in\Z[t]$ into powers of distinct monic irreducible factors over $\Q[t]$: $\chi_B(t)=\prod_{r=1}^s p_r(t)^{e_r}$. By Gauss's lemma, each $p_r(t)\in\Z[t]$ is monic with integer coefficients and degree $m_r:=\deg p_r\le d$. Fix $\blam\in\Lambda$, let $\mu:=\mu_{\blam}$, and let $p_r$ be the unique irreducible factor with $p_r(\mu)=0$. In the polynomial ring $\Q[t]$, the polynomial $q_r(t):=\prod_{r'\ne r}p_{r'}(t)^{e_{r'}}$ is coprime to $p_r(t)^{e_r}$; by B\'ezout's identity there exist $u_r,v_r\in\Q[t]$ with $u_r q_r+v_r p_r^{e_r}=1$, so $Q_r:=u_r(B)q_r(B)\in M_d(\Q)$ is the projection onto $W_r:=\ker(p_r(B)^{e_r})$ along $\bigoplus_{r'\ne r}W_{r'}$.

Next, work over the quotient field $K:=\Q[x]/(p_r(x))$ (writing $\bar{x}$ for the class of $x$ in $K$). Since $p_r$ is irreducible over $\Q$, its roots $\mu_1,\ldots,\mu_{m_r}\in\C$ are simple, so in $K[t]$ we have $p_r(t)=(t-\bar{x})\tilde{p}(t)$ with $\tilde{p}(\bar{x})=p_r'(\bar{x})\ne 0$; thus $(t-\bar{x})^{e_r}$ and $\tilde{p}(t)^{e_r}$ are coprime in $K[t]$. By B\'ezout's identity in $K[t]$, there exists a polynomial $R(t;\bar{x})\in K[t]$ (of degree $<m_r e_r$ in $t$, with each coefficient a $\Q$-linear combination of $1,\bar{x},\ldots,\bar{x}^{m_r-1}$) such that $R(t;\bar{x})\equiv 1\pmod{(t-\bar{x})^{e_r}}$ and $R(t;\bar{x})\equiv 0\pmod{\tilde{p}(t)^{e_r}}$. Substituting $\bar{x}\mapsto\mu_i$ (for any root $\mu_i$ of $p_r$) and $t\mapsto B$ yields the exact generalized-eigenspace projection $\pi_{\mu_i}=R(B;\mu_i)Q_r$ onto $E_{\mu_i}$. Clearing the finitely many rational denominators in $Q_r$ and $R(t;\bar{x})$ by a single integer $L_r\ge 1$ gives polynomials $g_{a,b}\in\Z[x]$ ($1\le a,b\le d$) such that for every root $\mu_i$ of $p_r$, the $(a,b)$ entry of $M_{\mu_i}:=L_r\pi_{\mu_i}$ is $g_{a,b}(\mu_i)$.

Now let $\xi\in\Z^d$ satisfy $\pi_\mu(\xi)\ne 0$, and put $M:=\max(1,\|\xi\|_2)$. Since $M_\mu\xi=L_r\pi_\mu(\xi)\ne 0$, some coordinate $a\in\{1,\ldots,d\}$ satisfies $h(\mu):=(M_\mu\xi)_a\ne 0$, where $h(x):=\sum_{b=1}^d \xi_b g_{a,b}(x)\in\Z[x]$. Let $C_{p_r}\in M_{m_r}(\Z)$ be the companion matrix of the monic integer polynomial $p_r(x)$, whose eigenvalues in $\C$ are precisely the simple roots $\mu_1,\ldots,\mu_{m_r}$. Then $h(C_{p_r})\in M_{m_r}(\Z)$ has integer determinant
\[
 N:=\det\big(h(C_{p_r})\big)=\prod_{i=1}^{m_r} h(\mu_i)\in\Z.
\]
Because $p_r$ is irreducible over $\Q$ and $h(\mu)\ne 0$, we have $\gcd(h,p_r)=1$ in $\Q[x]$, so $h(\mu_i)\ne 0$ for every $1\le i\le m_r$; hence $|N|\ge 1$. Meanwhile, for each $i$, $|h(\mu_i)|=|(M_{\mu_i}\xi)_a|\le\|M_{\mu_i}\|_{\mathrm{op}}\|\xi\|_2\le C_r M$, where $C_r:=\max_{1\le i\le m_r}\|M_{\mu_i}\|_{\mathrm{op}}\ge 1$. Consequently,
\[
 L_r\|\pi_\mu(\xi)\|_2\ge|h(\mu)|=\frac{|N|}{\prod_{\mu_i\ne\mu}|h(\mu_i)|}\ge\frac{1}{(C_r M)^{m_r-1}}\ge\frac{1}{(C_r M)^{d-1}}.
\]
Taking $c_{\bB}:=\min_r (L_r C_r^{d-1})^{-1}>0$ completes the proof.
\end{proof}

\begin{lemma}[Universal Hadamard norm-lacunarity with logarithmic horizon]\label{lem:lacunary}
Let $(\bB;\bP)=(B_1,\ldots,B_k;P_1,\ldots,P_k)$ be spectrally separated as $n\to+\infty$ (Definition~\ref{def:spectral-sep}\textup{(a)}). Then there exist a norm $\|\cdot\|_*$ on $\C^d$ equivalent to $\|\cdot\|_2$ and constants $\Lambda_0>1$, $C_1,C_2>0$ (depending only on $d,k,\bB,\bP$) such that for every nonzero tuple $\bxi=(\xi_1,\ldots,\xi_k)\in(\Z^d)^k\setminus\{0\}$ with $M:=\max_{1\le j\le k}\|\xi_j\|_2\ge 1$, setting
\[
 N_0(\bxi):=\big\lceil C_1\log(M+2)+C_2\big\rceil \ge 1,
\]
the frequency sequence $\Xi_{\bxi}(n):=\sum_{j=1}^k B_j^{P_j(n)}\xi_j\in\Z^d$ satisfies
\[
 \|\Xi_{\bxi}(n+1)\|_*\ge \Lambda_0\,\|\Xi_{\bxi}(n)\|_*>0 \qquad \text{for all } n\ge N_0(\bxi).
\]
\end{lemma}

\begin{proof}
Write $\C^d=\bigoplus_{\blam\in\Lambda}E_{\blam}$ for the joint generalized eigenspace decomposition of $(B_1,\ldots,B_k)$. On each $E_{\blam}$ ($m_{\blam}:=\dim E_{\blam}\le d$), write $B_j|_{E_{\blam}}=\lambda^{(j)}(I+N_{j,\blam})$, where $N_{1,\blam},\ldots,N_{k,\blam}$ are commuting nilpotent operators on $E_{\blam}$. By induction on dimension (commuting nilpotent operators admit a nonzero common eigenvector with eigenvalue $0$), there exists a basis $\{u_1,\ldots,u_{m_{\blam}}\}$ of $E_{\blam}$ in which every $N_{j,\blam}$ is strictly upper-triangular.

By Definition~\ref{def:spectral-sep}(a)(i), $|\lambda^{(j)}|\ne 1$ for every $\blam\in\Lambda$ and $1\le j\le k$. Set
\[
 \rho_*:=\min\big\{\max\big(|\lambda^{(j)}|,|\lambda^{(j)}|^{-1}\big):\blam\in\Lambda,\;1\le j\le k\big\}>1.
\]
Choose $\eta\in(0,1/2)$ so small that $\rho_1:=\rho_*(1-\eta)>1$ and $(1+\eta)/\rho_*<1$. Rescaling the basis to $\tilde{u}_r:=\delta^r u_r$ ($1\le r\le m_{\blam}$) for sufficiently small $\delta\in(0,1)$ multiplies every strictly upper-triangular entry $(a,b)$ ($a<b$) by $\delta^{b-a}\le\delta$, so in the $\ell^2$-norm $\|\cdot\|_{*,\blam}$ associated with $\{\tilde{u}_1,\ldots,\tilde{u}_{m_{\blam}}\}$ we have $\|N_{j,\blam}\|_{*,\blam}\le\eta/2$ and $\|(I+N_{j,\blam})^{-1}-I\|_{*,\blam}\le\eta$ for all $1\le j\le k$. Thus for every $w\in E_{\blam}$ and every $1\le j\le k$,
\begin{equation}\label{eq:one-step-growth}
 \|B_j^{\sgn(P_j)}w\|_{*,\blam}\ge |\lambda^{(j)}|^{\sgn(P_j)}(1-\eta)\|w\|_{*,\blam}.
\end{equation}
Define the direct-sum max-norm $\|v\|_*:=\max_{\blam\in\Lambda}\|\pi_{\blam}(v)\|_{*,\blam}$ on $\C^d$, which is equivalent to $\|\cdot\|_2$: $c_*\|\cdot\|_2\le\|\cdot\|_*\le C_*\|\cdot\|_2$.

Because $N_{j,\blam}^{d}=0$, the binomial expansion $(I+N_{j,\blam})^m=\sum_{r=0}^{d-1}\binom{m}{r}N_{j,\blam}^r$ (and similarly for $(I+N_{j,\blam})^{-m}=\sum_{r=0}^{d-1}\binom{m+r-1}{r}(-N_{j,\blam})^r$ for $m\ge 0$) gives a constant $C_N\ge 1$ such that for every $\blam\in\Lambda$, $1\le j\le k$, $m\in\Z$, and $v\in E_{\blam}$,
\begin{equation}\label{eq:poly-nilp}
 C_N^{-1}(1+|m|)^{-(d-1)}|\lambda^{(j)}|^m\|v\|_{*,\blam}
 \le \|B_j^m v\|_{*,\blam}
 \le C_N(1+|m|)^{d-1}|\lambda^{(j)}|^m\|v\|_{*,\blam}.
\end{equation}
Let $D_{\max}:=\max_j\deg P_j\ge 1$. Pick $n_0\ge 1$ large enough that for all $n\ge n_0$ and all $1\le j\le k$: $\sgn(P_j)\big(P_j(n+1)-P_j(n)\big)\ge 1$ (since $P_j(\Z)\subseteq\Z$ and $\deg P_j\ge 1$), $\sgn(P_j)P_j(n)\ge n/C_P$ for some $C_P\ge 1$, $|P_j(n)|\le C_P n^{D_{\max}}$, and whenever $\blam\in\Lambda$ and $1\le i<j\le k$ satisfy $\sgn(P_i)\log|\lambda^{(i)}|>0$ and $\sgn(P_j)\log|\lambda^{(j)}|>0$, by Definition~\ref{def:spectral-sep}(a)(ii) the non-constant polynomial $P_i(n)\log|\lambda^{(i)}|-P_j(n)\log|\lambda^{(j)}|$ has constant sign and satisfies
\[
 \big|P_i(n)\log|\lambda^{(i)}|-P_j(n)\log|\lambda^{(j)}|\big|\ge \gamma_0 n
\]
for all $n\ge n_0$ and a fixed constant $\gamma_0>0$ (independent of $\bxi$).

Now fix any nonzero $\bxi=(\xi_1,\ldots,\xi_k)\in(\Z^d)^k\setminus\{0\}$ with $M:=\max_j\|\xi_j\|_2\ge 1$. For each $\blam\in\Lambda$, partition $\{j:\pi_{\blam}(\xi_j)\ne 0\}$ into the growing set $G(\blam,\bxi):=\{j:\pi_{\blam}(\xi_j)\ne 0,\;\sgn(P_j)\log|\lambda^{(j)}|>0\}$ and the decaying set $D(\blam,\bxi):=\{j:\pi_{\blam}(\xi_j)\ne 0,\;\sgn(P_j)\log|\lambda^{(j)}|<0\}$.

\emph{Step 1: At least one $\blam\in\Lambda$ has $G(\blam,\bxi)\ne\emptyset$.} Choose $j$ with $\xi_j\ne 0$. Since $\xi_j\in\Z^d\setminus\{0\}$ and $\det B_j\ne 0$, for every $n\ge n_0$ we have $B_j^{P_j(n)}\xi_j\in\Z^d\setminus\{0\}$ (note $P_j(n)\ge 0$ when $B_j\notin\GL_d(\Z)$), so $\|B_j^{P_j(n)}\xi_j\|_2\ge 1$. If $j\notin G(\blam,\bxi)$ for every $\blam\in\Lambda$, then every nonzero component $\pi_{\blam}(\xi_j)$ would decay exponentially as $n\to\infty$ by~\eqref{eq:poly-nilp}, forcing $\|B_j^{P_j(n)}\xi_j\|_2\to 0$, a contradiction.

\emph{Step 2: Uniform growth on every $\blam$ with $G(\blam,\bxi)\ne\emptyset$.} Fix $\blam$ with $G(\blam,\bxi)\ne\emptyset$. By the pairwise gap $\gamma_0 n$, there is a unique index $j_*\in G(\blam,\bxi)$ maximizing $P_j(n)\log|\lambda^{(j)}|$ for all $n\ge n_0$, with $P_{j_*}(n)\log|\lambda^{(j_*)}|-P_j(n)\log|\lambda^{(j)}|\ge\gamma_0 n$ for every other $j\in G(\blam,\bxi)$. Write $w_{\blam}(n):=B_{j_*}^{P_{j_*}(n)}\pi_{\blam}(\xi_{j_*})$. By Lemma~\ref{lem:companion}, $\|\pi_{\blam}(\xi_{j_*})\|_{*,\blam}\ge c_* c_{\bB} M^{-(d-1)}$, whereas $\|\pi_{\blam}(\xi_j)\|_{*,\blam}\le C_* M$ for all $j$. Setting $\gamma_1:=\min(\gamma_0, C_P^{-1}\log\rho_*)>0$, \eqref{eq:poly-nilp} gives for all $n\ge n_0$ and all $j\ne j_*$:
\[
 \frac{\|B_j^{P_j(n)}\pi_{\blam}(\xi_j)\|_{*,\blam}}{\|w_{\blam}(n)\|_{*,\blam}}
 \le \frac{C_N^2(1+C_P n^{D_{\max}})^{2(d-1)} C_* M}{c_* c_{\bB} M^{-(d-1)}} \, e^{-\gamma_1 n}
 \le C_3 (1+n)^{2(d-1)D_{\max}} M^d e^{-\gamma_1 n}.
\]
Similarly, $\|w_{\blam}(n)\|_{*,\blam}\ge C_N^{-1}(1+C_P n^{D_{\max}})^{-(d-1)} c_* c_{\bB} M^{-(d-1)} e^{\gamma_1 n}$. Put $\varepsilon_0:=\frac{\rho_1-1}{4(\rho_1+1)}\in(0,1/4)$ and $\Lambda_0:=\frac{1+\rho_1}{2}>1$. Because $(1+n)^{2(d-1)D_{\max}} e^{-\gamma_1 n/2}$ is bounded on $n\ge 1$, there exist $C_1,C_2>0$ (independent of $\bxi$) such that for all $n\ge N_0(\bxi):=\lceil C_1\log(M+2)+C_2\rceil\ge n_0$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
 \item on every $\blam$ with $G(\blam,\bxi)\ne\emptyset$, $\sum_{j\ne j_*}\|B_j^{P_j(n)}\pi_{\blam}(\xi_j)\|_{*,\blam}\le\varepsilon_0\|w_{\blam}(n)\|_{*,\blam}$ and $\|w_{\blam}(n)\|_{*,\blam}\ge 20$;
 \item on every $\blam$ with $G(\blam,\bxi)=\emptyset$, $\|\pi_{\blam}(\Xi_{\bxi}(n))\|_{*,\blam}\le k C_N(1+C_P n^{D_{\max}})^{d-1}C_* M e^{-\gamma_1 n}\le 1$.
\end{enumerate}
For every $\blam$ with $G(\blam,\bxi)\ne\emptyset$ and $n\ge N_0(\bxi)$, since $\Delta_{j_*}(n):=P_{j_*}(n+1)-P_{j_*}(n)$ has $\sgn(P_{j_*})\Delta_{j_*}(n)\ge 1$, iterating~\eqref{eq:one-step-growth} $|\Delta_{j_*}(n)|$ times gives $\|w_{\blam}(n+1)\|_{*,\blam}\ge\rho_1\|w_{\blam}(n)\|_{*,\blam}$, whence
\begin{align*}
 \|\pi_{\blam}(\Xi_{\bxi}(n+1))\|_{*,\blam}
 &\ge (1-\varepsilon_0)\|w_{\blam}(n+1)\|_{*,\blam}
 \ge (1-\varepsilon_0)\rho_1\|w_{\blam}(n)\|_{*,\blam}\\
 &\ge \frac{(1-\varepsilon_0)\rho_1}{1+\varepsilon_0}\|\pi_{\blam}(\Xi_{\bxi}(n))\|_{*,\blam}
 \ge \Lambda_0\,\|\pi_{\blam}(\Xi_{\bxi}(n))\|_{*,\blam}.
\end{align*}
Furthermore, $\|\pi_{\blam}(\Xi_{\bxi}(n))\|_{*,\blam}\ge(1-\varepsilon_0)20>10>1$ on every growing $\blam$, while $\|\pi_{\blam}(\Xi_{\bxi}(n))\|_{*,\blam}\le 1$ on every decaying $\blam$. Since at least one growing $\blam$ exists (Step~1), the maximum defining $\|\Xi_{\bxi}(n)\|_*$ and $\|\Xi_{\bxi}(n+1)\|_*$ is attained solely over $\{\blam:G(\blam,\bxi)\ne\emptyset\}$, yielding $\|\Xi_{\bxi}(n+1)\|_*\ge\Lambda_0\|\Xi_{\bxi}(n)\|_*>0$ for all $n\ge N_0(\bxi)$.
\end{proof}

\subsection{Dimension-free $B_p$-Sidon concentration, polynomial nets, and binary-tree $r$-variation}\label{sec:sidon-engine}

\begin{lemma}[Kaplansky projection subadditivity and $B_p$-Sidon concentration on $\MM_\Theta$]\label{lem:sidon-conc}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Kaplansky subadditivity.)} In any finite von Neumann algebra $(\MM,\tau)$, $\tau(\1-(p\wedge q))\le\tau(\1-p)+\tau(\1-q)$ for all $p,q\in\PP(\MM)$, and $\tau(\1-\bigwedge_{j=1}^\infty p_j)\le\sum_{j=1}^\infty\tau(\1-p_j)$ for any sequence $(p_j)_{j\ge 1}\subset\PP(\MM)$.
 \item \textup{(Noncommutative $B_p$-Sidon moments and two-sided concentration on $\MM_\Theta$.)} Let $\Theta=-\Theta^T\in M_d(\R)$, let $\|\cdot\|_*$ be any norm on $\C^d$, let $\Lambda_0>1$, and let $(\Xi(n))_{n=1}^N\subset\Z^d$ ($N\ge 1$) satisfy $\|\Xi(n+1)\|_*\ge\Lambda_0\|\Xi(n)\|_*>0$ for all $1\le n<N$. For any complex coefficients $c_1,\ldots,c_N\in\C$ with $\sigma:=(\sum_{n=1}^N|c_n|^2)^{1/2}>0$, set $S:=\sum_{n=1}^N c_n U_{\Xi(n)}\in\MM_\Theta$.
 \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item For every integer $p\ge 1$, setting $K_p:=\lceil\log(2p+1)/\log\Lambda_0\rceil$ and partitioning $\{1,\ldots,N\}=\bigsqcup_{r=1}^{K_p}I_r$ into residue classes mod~$K_p$, each $S_r:=\sum_{n\in I_r}c_n U_{\Xi(n)}$ obeys
  \[
   \tau(|S_r|^{2p})=\tau(|S_r^*|^{2p})\le p!\left(\sum_{n\in I_r}|c_n|^2\right)^p.
  \]
  In the commutative case ($\Theta=0$), $\|S\|_{L^{2p}(\T^d,m)}\le\sqrt{p K_p}\,\sigma$ for every $p\ge 1$.
  \item There exist constants $C_{\Lambda_0},c_{\Lambda_0}>0$ (depending only on $\Lambda_0$) such that for every $\lambda>0$, there exists $e\in\PP(\MM_\Theta)$ satisfying
  \[
   \|Se\|_\infty\le\lambda, \qquad \|eS\|_\infty\le\lambda, \qquad
   \tau(\1-e)\le C_{\Lambda_0}\exp\!\left(-c_{\Lambda_0}\frac{\lambda^2/\sigma^2}{\log(4+\lambda^2/\sigma^2)}\right).
  \]
 \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Polar decomposition $(\1-p)q=v|(\1-p)q|$ gives $\ker((\1-p)q)=q^\perp\oplus(p\wedge q)$, so $v^*v=q-(p\wedge q)$ and $vv^*\le\1-p$; traciality gives $\tau(q)-\tau(p\wedge q)=\tau(v^*v)=\tau(vv^*)\le\tau(\1-p)$, i.e.\ $\tau(\1-(p\wedge q))\le\tau(\1-p)+\tau(\1-q)$. Induction gives finite intersections, and downward normality of $\tau$ on $q_m:=\bigwedge_{j=1}^m p_j\downarrow\bigwedge_{j=1}^\infty p_j$ gives the countable bound.

(b)(i) Fix $p\ge 1$ and $r\in\{1,\ldots,K_p\}$. Any consecutive indices $n<n'$ in $I_r$ satisfy $n'-n\ge K_p$, hence $\|\Xi(n')\|_*\ge\Lambda_0^{K_p}\|\Xi(n)\|_*\ge(2p+1)\|\Xi(n)\|_*$. We claim that if $m_1,\ldots,m_p,n_1,\ldots,n_p\in I_r$ satisfy $\sum_{a=1}^p\Xi(m_a)=\sum_{a=1}^p\Xi(n_a)$, then $(m_1,\ldots,m_p)$ is a permutation of $(n_1,\ldots,n_p)$. Indeed, set $b_j:=\#\{a:m_a=j\}-\#\{a:n_a=j\}\in\Z$ ($j\in I_r$), so $\sum_{j\in I_r}b_j\Xi(j)=0$ and $\sum_{j\in I_r}|b_j|\le 2p$. If not all $b_j=0$, let $J:=\max\{j\in I_r:b_j\ne 0\}$; then $|b_J|\ge 1$ and $\sum_{j<J}|b_j|\le 2p-1$, so the triangle inequality gives
\begin{align*}
 \|\Xi(J)\|_*\le|b_J|\,\|\Xi(J)\|_*
 &=\left\|\sum_{j\in I_r,\,j<J}b_j\Xi(j)\right\|_*\\
 &\le(2p-1)\max_{j\in I_r,\,j<J}\|\Xi(j)\|_*
 \le\frac{2p-1}{2p+1}\|\Xi(J)\|_*<\|\Xi(J)\|_*,
\end{align*}
a contradiction. Thus $b_j=0$ for all $j\in I_r$, proving permutation uniqueness.

Expanding $|S_r|^{2p}=(S_r^*S_r)^p$ and using the Weyl product rule~\eqref{eq:weyl-relations},
\[
 \tau(|S_r|^{2p})=\sum_{n_1,m_1,\ldots,n_p,m_p\in I_r}\overline{c_{n_1}}c_{m_1}\cdots\overline{c_{n_p}}c_{m_p}\,\zeta(\mathbf{n},\mathbf{m})\,\tau\!\Big(U_{\sum_{a=1}^p(\Xi(m_a)-\Xi(n_a))}\Big),
\]
where $|\zeta(\mathbf{n},\mathbf{m})|=1$. The trace vanishes unless $\sum_{a=1}^p\Xi(m_a)=\sum_{a=1}^p\Xi(n_a)$, in which case $(m_1,\ldots,m_p)$ is a permutation of $(n_1,\ldots,n_p)$ (at most $p!$ choices of $\mathbf{m}$ for each fixed $\mathbf{n}$, each giving $|\overline{c_{n_1}}c_{m_1}\cdots\overline{c_{n_p}}c_{m_p}|=\prod_{a=1}^p|c_{n_a}|^2$). Hence $\tau(|S_r|^{2p})\le p!\sum_{n_1,\ldots,n_p\in I_r}\prod_{a=1}^p|c_{n_a}|^2=p!(\sum_{n\in I_r}|c_n|^2)^p$. By traciality, $\tau(|S_r^*|^{2p})=\tau((S_rS_r^*)^p)=\tau(S_r(S_r^*S_r)^{p-1}S_r^*)=\tau(|S_r|^{2p})$. When $\Theta=0$, Minkowski's inequality in $L^{2p}(\T^d,m)$ plus Cauchy--Schwarz gives $\|S\|_{2p}\le\sum_{r=1}^{K_p}(p!)^{1/(2p)}\sigma_r\le\sqrt{p K_p}\,\sigma$.

(b)(ii) Put $u:=\lambda^2/\sigma^2>0$, $A_{\Lambda_0}:=1+2/\log\Lambda_0$ (so $K_p\le A_{\Lambda_0}\log(p+2)$ for all $p\ge 1$), $c_{\Lambda_0}:=(e^2 A_{\Lambda_0})^{-1}$, and $C_{\Lambda_0}:=4 A_{\Lambda_0}e^2\ge e$. Define $p:=\lfloor c_{\Lambda_0} u/\log(4+u)\rfloor$. If $p=0$, then $c_{\Lambda_0} u/\log(4+u)<1$, so $C_{\Lambda_0}\exp(-c_{\Lambda_0} u/\log(4+u))>4 A_{\Lambda_0}e>1$, and taking $e:=0$ satisfies all three assertions trivially.

Now suppose $p\ge 1$. Write $\sigma_r:=(\sum_{n\in I_r}|c_n|^2)^{1/2}$ ($1\le r\le K_p$) and $J_+:=\{r:\sigma_r>0\}$. By Cauchy--Schwarz, $\Sigma:=\sum_{r\in J_+}\sigma_r\le\sqrt{K_p}\,\sigma$. For each $r\in J_+$, set $\lambda_r:=\lambda\sigma_r/\Sigma\ge\lambda\sigma_r/(\sqrt{K_p}\,\sigma)$ and define
\[
 e_r:=\1_{[0,\lambda_r]}(|S_r|)\wedge\1_{[0,\lambda_r]}(|S_r^*|)\in\PP(\MM_\Theta).
\]
Then $\|S_r e_r\|_\infty=\||S_r|e_r\|_\infty\le\lambda_r$ and $\|e_r S_r\|_\infty=\||S_r^*|e_r\|_\infty\le\lambda_r$. By Markov's inequality on the spectral distributions of $|S_r|$ and $|S_r^*|$ together with part~(a) and part~(b)(i),
\[
 \tau(\1-e_r)\le\frac{\tau(|S_r|^{2p})+\tau(|S_r^*|^{2p})}{\lambda_r^{2p}}
 \le 2\,p!\left(\frac{\sqrt{K_p}\,\sigma}{\lambda}\right)^{2p}
 \le 2\left(\frac{p K_p}{u}\right)^p.
\]
Since $p\le c_{\Lambda_0}u/\log(4+u)\le u$, we have $\log(p+2)\le\log(4+u)$ and hence $p K_p/u\le p A_{\Lambda_0}\log(4+u)/u\le e^{-2}$. Setting $e:=\bigwedge_{r\in J_+}e_r\in\PP(\MM_\Theta)$ gives $\|Se\|_\infty\le\sum_{r\in J_+}\|S_r e_r\|_\infty\le\sum_{r\in J_+}\lambda_r=\lambda$, identically $\|eS\|_\infty\le\lambda$, and by part~(a) (using $\log(p+2)\le 2 e^{p/2}$ for all $p\ge 1$ and $p>c_{\Lambda_0}u/\log(4+u)-1$),
\[
 \tau(\1-e)\le\sum_{r\in J_+}\tau(\1-e_r)\le 2 K_p e^{-2p}\le 4 A_{\Lambda_0}e^{-3p/2}\le 4 A_{\Lambda_0}e^{-p}\le 4 A_{\Lambda_0}e\cdot\exp\!\left(-c_{\Lambda_0}\frac{u}{\log(4+u)}\right). \qedhere
\]
\end{proof}

\begin{lemma}[Univariate polynomial $\delta$-net]\label{lem:poly-net}
For any integers $D\ge 0$, $R\ge 1$, and any $\delta\in(0,1]$, there exists a finite set $\mathcal{N}_{D,R,\delta}\subset\R_D[n]$ with cardinality
\[
 |\mathcal{N}_{D,R,\delta}|\le\left(1+\frac{4\pi(D+1)R^D}{\delta}\right)^{D+1}
\]
such that for every $Q\in\R_D[n]$ there exists $\widetilde{Q}\in\mathcal{N}_{D,R,\delta}$ satisfying $|e(Q(n))-e(\widetilde{Q}(n))|\le\delta$ for all integers $n$ with $|n|\le R$.
\end{lemma}

\begin{proof}
Write $Q(n)=\sum_{j=0}^D\alpha_j n^j$. Replacing each $\alpha_j$ by $\alpha_j\bmod 1\in[0,1)$ leaves $e(Q(n))$ unchanged for all $n\in\Z$. Set $L:=\lceil\frac{2\pi(D+1)R^D}{\delta}\rceil\le 1+\frac{4\pi(D+1)R^D}{\delta}$, and let $\mathcal{N}_{D,R,\delta}$ consist of all polynomials $\widetilde{Q}(n)=\sum_{j=0}^D\tilde{\alpha}_j n^j$ with $\tilde{\alpha}_j\in\{\frac{2\ell+1}{2L}:0\le\ell<L\}$. Then $|\mathcal{N}_{D,R,\delta}|=L^{D+1}$, and for any $\alpha\in[0,1)^{D+1}$ choosing the nearest grid point gives $|\alpha_j-\tilde{\alpha}_j|\le\frac{1}{2L}$, whence for all $|n|\le R$ (using $R^0=1$ when $D=0$),
\[
 |e(Q(n))-e(\widetilde{Q}(n))|\le 2\pi\sum_{j=0}^D|\alpha_j-\tilde{\alpha}_j||n|^j\le 2\pi(D+1)R^D\cdot\frac{1}{2L}\le\frac{\delta}{2}\le\delta. \qedhere
\]
\end{proof}

\begin{lemma}[Binary-tree chaining $r$-variation bound]\label{lem:tree-vr}
Let $m\ge 0$, let $(a_k)_{k=0}^{2^m}\subset\C$, and for $0\le s\le m$ and $1\le u\le 2^s$ put $\Delta_{s,u}:=a_{u 2^{m-s}}-a_{(u-1)2^{m-s}}$. Then for every $r>1$, setting $A_r:=(\sum_{s=0}^\infty(s+1)^{-r/(r-1)})^{r-1}<\infty$,
\[
 \big\|(a_k)_{k=0}^{2^m}\big\|_{\Var^r}^r \le 2^{r-1} A_r \sum_{s=0}^m (s+1)^r \sum_{u=1}^{2^s} |\Delta_{s,u}|^r.
\]
\end{lemma}

\begin{proof}
We first note that every integer interval $[a,b]\subseteq[0,2^m]$ ($a<b$) decomposes as a disjoint union of dyadic intervals $I_{s,u}=[(u-1)2^{m-s},u2^{m-s}]$ ($0\le s\le m$) containing at most $2$ intervals at each level $s$. Indeed, if $[a,b]$ is itself a dyadic interval $I_{s,u}$, we take that single interval. Otherwise, let $p\in\{1,\ldots,m\}$ be the smallest integer such that the open interval $(a,b)$ contains a multiple $c=v 2^{m-p}$ of $2^{m-p}$. Because $0,2^m\notin(a,b)$, $c$ is unique (two consecutive multiples of $2^{m-p}$ in $(a,b)$ would include a multiple of $2^{m-(p-1)}$ in $(a,b)$, contradicting minimality of $p$ for $p\ge 2$, and impossible in $(0,2^m)$ for $p=1$). Moreover, $0<c-a\le 2^{m-p}$ and $0<b-c\le 2^{m-p}$ (otherwise $(a,b)$ would contain $(v-1)2^{m-p}$ or $(v+1)2^{m-p}$). If $c-a=2^{m-p}$, then $[a,c]=I_{p,v}$ is a single level-$p$ dyadic interval; if $c-a<2^{m-p}$, reading the binary expansion $c-a=\sum_{s=p+1}^m\epsilon_s 2^{m-s}$ ($\epsilon_s\in\{0,1\}$) leftward from $c$ decomposes $[a,c]$ into at most $1$ dyadic interval per level $s\in\{p+1,\ldots,m\}$. Symmetrically, $[c,b]$ is either the single level-$p$ dyadic interval $I_{p,v+1}$ (if $b-c=2^{m-p}$) or a union of at most $1$ dyadic interval per level $s\in\{p+1,\ldots,m\}$ (if $b-c<2^{m-p}$). In every case $[a,b]$ is a disjoint union of dyadic intervals with at most $2$ intervals at each level $s\in\{0,\ldots,m\}$.

Now let $0\le k_0<k_1<\cdots<k_J\le 2^m$ be any partition, and let $D_j(s)\subseteq\{1,\ldots,2^s\}$ be the level-$s$ dyadic indices in the decomposition of $[k_{j-1},k_j]$. Then $|D_j(s)|\le 2$, and because the intervals $(k_{j-1},k_j]$ are pairwise disjoint, $D_1(s),\ldots,D_J(s)$ are pairwise disjoint for each fixed $s$. By H\"older's inequality (with conjugate exponents $r$ and $r/(r-1)$) and $(x+y)^r\le 2^{r-1}(x^r+y^r)$,
\[
 |a_{k_j}-a_{k_{j-1}}|^r
 \le \left(\sum_{s=0}^m (s+1)^{-1}\cdot(s+1)\sum_{u\in D_j(s)}|\Delta_{s,u}|\right)^r
 \le 2^{r-1} A_r \sum_{s=0}^m (s+1)^r \sum_{u\in D_j(s)} |\Delta_{s,u}|^r.
\]
Summing over $j=1,\ldots,J$ and using disjointness of $D_1(s),\ldots,D_J(s)$ yields the claim.
\end{proof}

\subsection{Maximal ergodic inequalities and Sch\"affer--Sz.-Nagy dilation}\label{sec:maximal-engine}

To keep the $L^\infty$ upgrades and universal return-times theorems self-contained, we record elementary proofs of Hopf--Birkhoff's classical weak-$(1,1)$ bound, Yeadon's noncommutative weak-$(1,1)$ bound, operator Cauchy--Schwarz, and the Sch\"affer--Sz.-Nagy unitary dilation.

\begin{lemma}[Operator Cauchy--Schwarz, Hopf--Birkhoff, and Yeadon maximal bounds]\label{lem:maximal}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Operator Cauchy--Schwarz.)} In any von Neumann algebra $\MM$, for any $N\ge 1$ and $a_1,\ldots,a_N,b_1,\ldots,b_N\in\MM$,
 \[
  \Big(\frac{1}{N}\sum_{n=1}^N a_n b_n\Big)^*\Big(\frac{1}{N}\sum_{n=1}^N a_n b_n\Big) \le \left(\max_{1\le n\le N}\|a_n\|_\infty^2\right)\frac{1}{N}\sum_{n=1}^N b_n^* b_n,
 \]
 and for any $e\in\PP(\MM)$,
 \begin{align*}
  \left\|\Big(\frac{1}{N}\sum_{n=1}^N a_n b_n\Big)e\right\|_\infty &\le \big(\max_n\|a_n\|_\infty\big)\left\|e\Big(\frac{1}{N}\sum_{n=1}^N b_n^* b_n\Big)e\right\|_\infty^{1/2},\\
  \left\|e\Big(\frac{1}{N}\sum_{n=1}^N b_n a_n\Big)\right\|_\infty &\le \big(\max_n\|a_n\|_\infty\big)\left\|e\Big(\frac{1}{N}\sum_{n=1}^N b_n b_n^*\Big)e\right\|_\infty^{1/2}.
 \end{align*}
 \item \textup{(Classical Hopf--Birkhoff weak-$(1,1)$ maximal inequality.)} Let $(X,\BB,\mu,T)$ be any probability-preserving system (not necessarily invertible), $h\in L^1(X,\mu)$ with $h\ge 0$, and $\lambda>0$. Setting $A_N(T)(h):=\frac{1}{N}\sum_{n=0}^{N-1}h\circ T^n$, we have $\mu(\sup_{N\ge 1}A_N(T)(h)>\lambda)\le\frac{1}{\lambda}\int_X h\,d\mu$.
 \item \textup{(Yeadon weak-$(1,1)$ maximal inequality.)} Let $(\MM,\tau)$ be a finite von Neumann algebra and $\Phi:\MM\to\MM$ a normal positive sub-unital ($\Phi(\1)\le\1$) sub-tracial ($\tau\circ\Phi\le\tau$) linear map. For every $x\in\MM_+$ and $\lambda>0$, there exists $e\in\PP(\MM)$ such that
 \[
  \tau(\1-e)\le\frac{4}{\lambda}\tau(x) \qquad\text{and}\qquad e A_N(\Phi)(x) e\le\lambda e \quad (\forall\,N\ge 1),
 \]
 where $A_N(\Phi)(x):=\frac{1}{N}\sum_{n=0}^{N-1}\Phi^n(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Expanding $\sum_{m,n=1}^N(a_m b_m - a_n b_n)^*(a_m b_m - a_n b_n)\ge 0$ yields
\[
 \Big(\frac{1}{N}\sum_{n=1}^N a_n b_n\Big)^*\Big(\frac{1}{N}\sum_{n=1}^N a_n b_n\Big)
 \le \frac{1}{N}\sum_{n=1}^N b_n^* a_n^* a_n b_n
 \le \big(\max_n\|a_n\|_\infty^2\big)\frac{1}{N}\sum_{n=1}^N b_n^* b_n;
\]
conjugating by $e$ and taking $\|\cdot\|_\infty^{1/2}$ gives the right-hand norm bound, and taking adjoints yields the left-hand bound for $\frac{1}{N}\sum_{n=1}^N b_n a_n$.

(b) Fix $M\ge 1$, put $g:=h-\lambda$ and $S_n:=\sum_{j=0}^{n-1}g\circ T^j$ ($S_0:=0$), and define $E_M:=\{\max_{1\le n\le M}S_n>0\}$ and $M_M:=\max_{0\le n\le M}S_n\ge 0$. On $E_M$, we have $\max_{1\le n\le M}S_n=M_M=g+\max_{0\le n\le M-1}S_n\circ T\le g+M_M\circ T$, whereas $M_M=0$ on $X\setminus E_M$. Integrating over $E_M$ and using $M_M\circ T\ge 0$ and $T_*\mu=\mu$ yields
\[
 \int_{E_M} g\,d\mu \ge \int_{E_M}(M_M-M_M\circ T)\,d\mu \ge \int_X (M_M - M_M\circ T)\,d\mu = 0,
\]
so $\lambda\mu(E_M)\le\int_{E_M}h\,d\mu\le\int_X h\,d\mu$. Letting $M\to\infty$ by monotone convergence gives
\[
 \mu\!\Big(\sup_{N\ge 1}A_N(T)(h)>\lambda\Big)\le\frac{1}{\lambda}\int_X h\,d\mu.
\]

(c) First construct the predual adjoint $\Phi_*:\MM\to\MM$: for $y\in[0,\1]_\MM$, the sesquilinear form $\omega_y(a,b):=\tau(y\Phi(b^*a))$ satisfies $|\omega_y(a,b)|\le\|a\|_2\|b\|_2$ on $L^2(\MM,\tau)$ (since $\tau(y\Phi(a^*a))\le\tau(\Phi(a^*a))\le\tau(a^*a)$), giving $H_y\in B(L^2(\MM,\tau))$ with $\langle H_y a,b\rangle=\omega_y(a,b)$. For $c\in\MM$, we have $\langle H_y(ca),b\rangle=\tau(y\Phi(b^*ca))=\langle H_y a,c^*b\rangle=\langle c(H_y a),b\rangle$, so $H_y\in L(\MM)'=R(\MM)$, i.e.\ $H_y=R_{\Phi_*(y)}$ for a unique $\Phi_*(y)\in[0,\1]_\MM$ obeying $\tau(\Phi_*(y)z)=\tau(y\Phi(z))$ ($z\in\MM$); extending linearly yields a normal positive sub-unital sub-tracial map $\Phi_*:\MM\to\MM$.

Now fix $x\in\MM_+$ and $\lambda>0$, and set $S_n:=\sum_{j=0}^{n-1}\Phi^j(x-\lambda\1)\ge n(A_n(\Phi)(x)-\lambda\1)$ (since $\Phi^j(\1)\le\1$). For each $N\ge 1$, the set $\mathcal{K}_N:=\{(b_1,\ldots,b_N)\in\MM_+^N:\sum_{n=1}^N b_n\le\1\}$ is weak$^*$-compact in $\MM^N$, so the weak$^*$-continuous functional $\Lambda_N(\mathbf{b}):=\sum_{n=1}^N\tau(b_n S_n)$ attains its maximum at some $\mathbf{b}^*=(b_1^*,\ldots,b_N^*)\in\mathcal{K}_N$. Define $a_N:=\sum_{n=1}^N b_n^*\in[0,\1]_\MM$ and $d_N:=\1-a_N\in[0,\1]_\MM$.
\begin{itemize}[leftmargin=1.8em]
 \item For any $y\in[0,\1]_\MM$ and $1\le m\le N$, replacing $b_m^*$ by $b_m^*+d_N^{1/2}yd_N^{1/2}$ stays in $\mathcal{K}_N$, so maximality forces $\tau(d_N^{1/2}yd_N^{1/2}S_m)\le 0$ for all $y\in[0,\1]_\MM$, hence $d_N^{1/2}S_m d_N^{1/2}\le 0$, i.e.\ $d_N^{1/2}A_m(\Phi)(x)d_N^{1/2}\le\lambda d_N$ for all $1\le m\le N$.
 \item Setting $\tilde{b}_n:=\Phi_*(b_{n+1}^*)$ ($1\le n\le N-1$) and $\tilde{b}_N:=0$ yields $\tilde{\mathbf{b}}\in\mathcal{K}_N$ (since $\sum\tilde{b}_n=\Phi_*(\sum_{n=2}^N b_n^*)\le\Phi_*(\1)\le\1$), so $\Lambda_N(\tilde{\mathbf{b}})\le\Lambda_N(\mathbf{b}^*)$. Using $S_{n+1}=(x-\lambda\1)+\Phi(S_n)$,
 \[
  \sum_{n=1}^N\tau(b_n^* S_n)\ge\sum_{n=1}^{N-1}\tau\big(\Phi_*(b_{n+1}^*)S_n\big)=\sum_{n=2}^N\tau\big(b_n^*\Phi(S_{n-1})\big)=\sum_{n=2}^N\tau\big(b_n^*(S_n-(x-\lambda\1))\big).
 \]
 Subtracting the common terms and adding $\tau(b_1^*(x-\lambda\1))=\tau(b_1^* S_1)$ gives $\tau(a_N(x-\lambda\1))\ge 0$, so $\tau(\1-d_N)=\tau(a_N)\le\frac{1}{\lambda}\tau(a_N x)\le\frac{1}{\lambda}\tau(x)$.
\end{itemize}
By Banach--Alaoglu, let $d_\infty\in[0,\1]_\MM$ be a weak$^*$-cluster point of $(d_N)_{N\ge 1}$. Then $\tau(\1-d_\infty)\le\tau(x)/\lambda$. Multiplying $d_N^{1/2}A_m(\Phi)(x)d_N^{1/2}\le\lambda d_N$ on both sides by $d_N^{1/2}$ yields $d_N A_m(\Phi)(x)d_N\le\lambda d_N^2\le\lambda d_N$, so $\|A_m(\Phi)(x)^{1/2}d_N\xi\|_2^2\le\lambda\langle d_N\xi,\xi\rangle$ for all $\xi\in\MM$ and $1\le m\le N$; weak lower semicontinuity of $\|\cdot\|_2^2$ on $L^2(\MM,\tau)$ along the cluster subnet gives $\|A_m(\Phi)(x)^{1/2}d_\infty\xi\|_2^2\le\lambda\langle d_\infty\xi,\xi\rangle$, i.e.\ $d_\infty A_m(\Phi)(x)d_\infty\le\lambda d_\infty$ for all $m\ge 1$. Finally set $e:=\1_{[1/2,1]}(d_\infty)\in\PP(\MM)$ and $c:=d_\infty^{-1}e\in[e,2e]$. Then $\tau(\1-e)\le 2\tau(\1-d_\infty)\le\frac{2}{\lambda}\tau(x)$, and $e A_m(\Phi)(x)e=c(d_\infty A_m(\Phi)(x)d_\infty)c\le\lambda c d_\infty c=\lambda c\le 2\lambda e$ for all $m\ge 1$. Replacing $\lambda$ by $\lambda/2$ yields $\tau(\1-e)\le\frac{4}{\lambda}\tau(x)$ and $eA_m(\Phi)(x)e\le\lambda e$.
\end{proof}

\begin{lemma}[Sch\"affer--Sz.-Nagy unitary dilation and spectral transfer]\label{lem:sznagy}
Let $C$ be a contraction ($\|C\|\le 1$) on a Hilbert space $\HH$. Then there exist a Hilbert space $\KK\supseteq\HH$ and a unitary $U\in\UU(\KK)$ with $P_\HH U^n|_\HH=C^n$ for all $n\ge 0$. Consequently, for any finite von Neumann algebra $(\MM,\tau)$, any $a_1,\ldots,a_N\in\MM$, and any $y\in\HH$, there is a positive Borel measure $\nu_y$ on $\T$ with $\nu_y(\T)=\|y\|_\HH^2$ such that
\begin{equation}\label{eq:sznagy}
 \left\|\sum_{n=1}^N a_n\otimes C^n y\right\|_{L^2(\MM,\tau)\otimes\HH}^2 \le \int_\T\left\|\sum_{n=1}^N e(n\theta)a_n\right\|_{L^2(\MM,\tau)}^2\,d\nu_y(\theta).
\end{equation}
\end{lemma}

\begin{proof}
Set $D_C:=(I-C^*C)^{1/2}$ and $D_{C^*}:=(I-CC^*)^{1/2}$; polynomial approximation of $\sqrt{u}$ on $[0,1]$ applied to $C(I-C^*C)=(I-CC^*)C$ gives $CD_C=D_{C^*}C$ and $D_C C^*=C^*D_{C^*}$. On $\KK:=\bigoplus_{m\in\Z}\HH_m$ ($\HH_m:=\HH$, identifying $\HH=\HH_0$), define $(Uh)_0:=Ch_0+D_{C^*}h_{-1}$, $(Uh)_1:=D_C h_0-C^*h_{-1}$, $(Uh)_m:=h_{m-1}$ ($m\notin\{0,1\}$). Direct expansion using $C^*D_{C^*}=D_C C^*$, $C^*C+D_C^2=I$, and $D_{C^*}^2+CC^*=I$ shows $\|Uh\|_\KK^2=\|h\|_\KK^2$; its adjoint $(U^*g)_{-1}=D_{C^*}g_0-Cg_1$, $(U^*g)_0=C^*g_0+D_C g_1$, $(U^*g)_m=g_{m+1}$ ($m\notin\{-1,0\}$) is likewise isometric, so $U$ is unitary. Induction gives $(U^n h)_m=0$ ($m<0$) and $(U^n h)_0=C^n h_0$ for $h\in\HH_0$, so $P_\HH U^n|_\HH=C^n$. Letting $E_U$ be the spectral measure of $U$ on $\T$ and $\nu_y(\cdot):=\langle E_U(\cdot)y,y\rangle_\KK$ gives
\begin{align*}
 \left\|\sum_{n=1}^N a_n\otimes C^n y\right\|_{L^2(\MM)\otimes\HH}^2
 &\le \left\|\sum_{n=1}^N a_n\otimes U^n y\right\|_{L^2(\MM)\otimes\KK}^2
 = \sum_{n,m=1}^N \langle a_n,a_m\rangle_{L^2(\MM)}\int_\T e((n-m)\theta)\,d\nu_y(\theta)\\
 &= \int_\T\left\|\sum_{n=1}^N e(n\theta)a_n\right\|_{L^2(\MM)}^2\,d\nu_y(\theta). \qedhere
\end{align*}
\end{proof}

\section{Classical Tori: Proof of Theorem~\ref{thm:classical-uww}}\label{sec:classical-uww}

\begin{proof}[Proof of Theorem~\ref{thm:classical-uww}]
Set $B_j:=A_j^T\in M_d(\Z)$ ($1\le j\le k$), so $(e_{\xi_j}\circ T_{A_j}^{P_j(n)})(x)=e(\langle B_j^{P_j(n)}\xi_j,x\rangle)$. Let $\|\cdot\|_*$, $\Lambda_0>1$, $C_1,C_2>0$, and $N_0(\bxi)=\lceil C_1\log(M+2)+C_2\rceil$ be given by Lemma~\ref{lem:lacunary} applied to $(\bB;\bP)$, and let $C_{\Lambda_0},c_{\Lambda_0}>0$ be given by Lemma~\ref{lem:sidon-conc}(b)(ii).

\medskip
\noindent\textbf{Part (a).} First consider a single nonzero frequency tuple $\bxi=(\xi_1,\ldots,\xi_k)\in(\Z^d)^k\setminus\{0\}$ (with $M:=\max_j\|\xi_j\|_2\ge 1$), and write $\Xi_{\bxi}(n):=\sum_{j=1}^k B_j^{P_j(n)}\xi_j$ and
\[
 S_N(\bxi,Q)(x):=\frac{1}{N}\sum_{n=1}^N e(Q(n))\,e(\langle\Xi_{\bxi}(n),x\rangle).
\]
Fix a degree $D\ge 0$. For $N\ge\max(2,N_0(\bxi)+1)$, split the sum into $1\le n\le N_0(\bxi)$ (bounded uniformly by $N_0(\bxi)/N$) and the lacunary tail $N_0(\bxi)<n\le N$. Put $\eta_{N,D}:=B_D N^{-1/2}\log N$, where $B_D\ge 4$ will be chosen depending only on $D$ and $\Lambda_0$. Let $\mathcal{N}_N:=\mathcal{N}_{D,N,\eta_{N,D}/2}$ be the polynomial net of Lemma~\ref{lem:poly-net} with $\delta:=\min(1,\eta_{N,D}/2)$, so $|\mathcal{N}_N|\le(1+8\pi(D+1)N^D/\delta)^{D+1}\le C_D N^{(D+1)(D+2)}$ for all $N\ge 2$. For each $\widetilde{Q}\in\mathcal{N}_N$, the lacunary tail $T_N(\widetilde{Q}):=\frac{1}{N}\sum_{n=N_0(\bxi)+1}^N e(\widetilde{Q}(n))e(\langle\Xi_{\bxi}(n),x\rangle)$ has $\ell^2$-weight $\sigma^2\le 1/N$. Applying Lemma~\ref{lem:sidon-conc}(b)(ii) (with $\Theta=0$) at threshold $\lambda:=\eta_{N,D}/2$ gives $u=\lambda^2/\sigma^2\ge\frac{1}{4}B_D^2(\log N)^2$. Since $t\mapsto t-\log(4+t^2)$ has positive derivative $\frac{(t-1)^2+3}{4+t^2}>0$ on $\R$ and is positive at $t=3$, for every $B_D\ge 9$ and every $N\ge 2$ we have $t:=\frac{1}{2}B_D\log N\ge\frac{9}{2}\log 2>3$ and hence $\log(4+t^2)<t$; as $u\mapsto u/\log(4+u)$ is increasing on $(0,\infty)$, this yields $\frac{u}{\log(4+u)}\ge\frac{t^2}{\log(4+t^2)}>t=\frac{1}{2}B_D\log N$. Choosing $B_D\ge 9$ large enough that $c_{\Lambda_0}\frac{B_D}{2}\ge (D+1)(D+2)+4$ gives $c_{\Lambda_0}\frac{u}{\log(4+u)}\ge\big((D+1)(D+2)+4\big)\log N$ for all $N\ge 2$, whence
\[
 m\!\left(\sup_{Q\in\R_D[n]}\left|\frac{1}{N}\sum_{n=N_0(\bxi)+1}^N e(Q(n))e(\langle\Xi_{\bxi}(n),x\rangle)\right|>\eta_{N,D}\right)
 \le |\mathcal{N}_N|\cdot C_{\Lambda_0} N^{-(D+1)(D+2)-4}
 \le C_D' N^{-4}.
\]
Note that the supremum over $Q\in\R_D[n]$ equals the countable supremum over $Q\in\Q_D[n]$ and is strictly $\BB$-measurable. Since $\sum_{N=2}^\infty N^{-4}<\infty$, Borel--Cantelli gives an $m$-full-measure set $X_{\bxi,D}\subseteq\T^d$ on which $\sup_{Q\in\R_D[n]}|S_N(\bxi,Q)(x)|\le N_0(\bxi)/N + B_D N^{-1/2}\log N$ for all sufficiently large $N$, hence $\sup_{Q\in\R_D[n]}|S_N(\bxi,Q)(x)|=O_{x,\bxi,D}(N^{-1/2}\log N)$ for all $N\ge 2$. Intersecting over the countable set $(\bxi,D)\in\big((\Z^d)^k\setminus\{0\}\big)\times\Z_{\ge 0}$ produces a single $m$-full-measure set $X_0\subseteq\T^d$ on which this $O(N^{-1/2}\log N)$ rate holds for every $\bxi\ne 0$ and $D\ge 0$, and therefore by finite linearity for every tuple $f_1,\ldots,f_k\in\AAcal_{\mathrm{trig}}(\T^d)$.

For general $f_1,\ldots,f_k\in\AAcal_W(\T^d)$, expanding $\Delta_n(x)=\sum_{\bxi\ne 0}\big(\prod_{j=1}^k\widehat{f}_j(\xi_j)\big)e(\langle\Xi_{\bxi}(n),x\rangle)$ converges absolutely and uniformly in $(n,x)$ (with $\sum_{\bxi\ne 0}\prod_{j=1}^k|\widehat{f}_j(\xi_j)|\le\prod_{j=1}^k\|f_j\|_W<\infty$). Given $\eta>0$, pick a finite subset $F\subset(\Z^d)^k\setminus\{0\}$ such that $\sum_{\bxi\notin F\cup\{0\}}\prod_{j=1}^k|\widehat{f}_j(\xi_j)|<\eta/2$. Then for every $x\in X_0$ and every $D\ge 0$,
\[
 \limsup_{N\to\infty}\sup_{Q\in\R_D[n]}\left|\frac{1}{N}\sum_{n=1}^N e(Q(n))\Delta_n(x)\right|
 \le \frac{\eta}{2}+\sum_{\bxi\in F}\Big(\prod_{j=1}^k|\widehat{f}_j(\xi_j)|\Big)\limsup_{N\to\infty}\sup_{Q\in\R_D[n]}|S_N(\bxi,Q)(x)|=\frac{\eta}{2}.
\]
Letting $\eta\downarrow 0$ proves Part~(a).

\medskip
\noindent\textbf{Part (b).} Assume $P_j(n)=c_j n$ ($c_j\in\Z\setminus\{0\}$, with $c_j>0$ if $A_j\notin\GL_d(\Z)$) and let $f_1,\ldots,f_k\in L^\infty(\T^d,m)$; by homogeneity assume $\|f_j\|_\infty\le 1$ ($1\le j\le k$). Since $\AAcal_{\mathrm{trig}}(\T^d)$ is dense in $L^2(\T^d,m)$, for each $r\ge 1$ and $1\le j\le k$ we can pick $g_{j,r}\in\AAcal_{\mathrm{trig}}(\T^d)$ with $\|f_j-g_{j,r}\|_{L^1}\le 2^{-3r}$ and $\|g_{j,r}\|_\infty\le 1$ (simply convolve $f_j$ with the $d$-dimensional Fej\'er kernel $K_{M_r}(x)=\prod_{a=1}^d\frac{1}{M_r+1}(\frac{\sin(\pi(M_r+1)x_a)}{\sin(\pi x_a)})^2\ge 0$, a nonnegative trigonometric polynomial of integral $1$, so $\|f_j*K_{M_r}\|_\infty\le\|f_j\|_\infty\le 1$ and $\|f_j*K_{M_r}-f_j\|_{L^1}\to 0$ as $M_r\to\infty$). Set $T_j:=T_{A_j}^{c_j}$ (which preserves $m$). Telescoping across the $k$ factors gives for every $N\ge 1$, every $Q\in\R[n]$, and every $x\in\T^d$:
\[
 \left|\frac{1}{N}\sum_{n=1}^N e(Q(n))\big(\Delta_n(x)-\Delta_n^{(r)}(x)\big)\right|
 \le \sum_{j=1}^k\left(\frac{1}{N}\sum_{n=1}^N |f_j-g_{j,r}|(T_j^n x)+\|f_j-g_{j,r}\|_{L^1}\right),
\]
where $\Delta_n^{(r)}$ is formed from $g_{1,r},\ldots,g_{k,r}$. Notice that $\frac{1}{N}\sum_{n=1}^N h(T_j^n x)=A_N(T_j)(h\circ T_j)(x)$ and $\|h\circ T_j\|_{L^1}=\|h\|_{L^1}$. Applying Lemma~\ref{lem:maximal}(b) to $T_j$ and $h=|f_j-g_{j,r}|\circ T_j$ at threshold $\lambda=2^{-r}$ gives a measurable set $E_{j,r}$ with $m(E_{j,r})\le 2^r\|f_j-g_{j,r}\|_{L^1}\le 2^{-2r}$ outside which $\sup_{N\ge 1}\frac{1}{N}\sum_{n=1}^N|f_j-g_{j,r}|(T_j^n x)\le 2^{-r}$. By Borel--Cantelli, $X_1:=X_0\setminus\limsup_{r\to\infty}\bigcup_{j=1}^k E_{j,r}$ has $m(X_1)=1$, and for every $x\in X_1$, $D\ge 0$, and all sufficiently large $r$,
\begin{align*}
 \limsup_{N\to\infty}\sup_{Q\in\R_D[n]}\left|\frac{1}{N}\sum_{n=1}^N e(Q(n))\Delta_n(x)\right|
 &\le k(2^{-r}+2^{-3r})\\
 &\quad+\limsup_{N\to\infty}\sup_{Q\in\R_D[n]}\left|\frac{1}{N}\sum_{n=1}^N e(Q(n))\Delta_n^{(r)}(x)\right|
 \le 2k\,2^{-r}.
\end{align*}
Letting $r\to\infty$ establishes Part~(b).

\medskip
\noindent\textbf{Part (c).} Define the universal full-measure set $X_{\mathrm{univ}}$ as $X_0$ under~(a) and $X_1$ under~(b), fixing trigonometric-polynomial approximants $g_{j,r}\in\AAcal_{\mathrm{trig}}(\T^d)$ completely independent of any target system: under~(a), choose finite Fourier truncations with $\|f_j-g_{j,r}\|_W\le 2^{-r}$ and $\|g_{j,r}\|_\infty\le\|f_j\|_W$ (giving $\|\Delta_n-\Delta_n^{(r)}\|_\infty\le C_f 2^{-r}$ uniformly in $(n,x)$); under~(b), use the Fej\'er approximants from Part~(b). Now let $(Y,\mathcal{Y},\nu,S)$ be an arbitrary probability-preserving system and $g\in L^1(Y,\nu)$.

First assume $g\in L^\infty(Y,\nu)$ with $\|g\|_\infty\le 1$. Fix $x\in X_{\mathrm{univ}}$ and $r\ge 1$, and set $U_N^{(r)}(y):=\frac{1}{N}\sum_{n=1}^N\Delta_n^{(r)}(x)\,g(S^n y)$. Since $S$ induces an isometry (hence contraction) $C_S$ on $\HH:=L^2(Y,\nu)$, Lemma~\ref{lem:sznagy} (with $(\MM,\tau)=(\C,\mathrm{id})$) and Part~(a)'s rate at $D=1$ give
\begin{align*}
 \|U_N^{(r)}\|_{L^2(Y,\nu)}^2
 &\le \int_\T\left|\frac{1}{N}\sum_{n=1}^N e(n\theta)\Delta_n^{(r)}(x)\right|^2 d\nu_g(\theta)\\
 &\le \|g\|_{L^2}^2\sup_{\theta\in\T}\left|\frac{1}{N}\sum_{n=1}^N e(n\theta)\Delta_n^{(r)}(x)\right|^2
 \le C(x,r)^2 N^{-1}(\log N)^2
\end{align*}
for all $N\ge 2$. For each integer $s\ge 1$, along the lacunary sequence $N_{s,m}:=\lfloor(1+2^{-s})^m\rfloor$ (starting at the smallest $m_0(s)$ with $N_{s,m_0(s)}\ge 2$), $\sum_{m=m_0(s)}^\infty N_{s,m}^{-1}(\log N_{s,m})^2<\infty$, so $\sum_{m=m_0(s)}^\infty\|U_{N_{s,m}}^{(r)}\|_{L^2}^2<\infty$ and hence $U_{N_{s,m}}^{(r)}(y)\to 0$ as $m\to\infty$ for $\nu$-a.e.\ $y\in Y$. For $N\in[N_{s,m},N_{s,m+1})$, direct comparison using $|\Delta_n^{(r)}(x)|\le M_r:=2\prod_j\|g_{j,r}\|_\infty$ and $\|g\|_\infty\le 1$ gives $|U_N^{(r)}(y)-U_{N_{s,m}}^{(r)}(y)|\le 2M_r\frac{N_{s,m+1}-N_{s,m}}{N_{s,m}}\le 4 M_r 2^{-s}$ for all large $m$, whence $\limsup_{N\to\infty}|U_N^{(r)}(y)|\le 4 M_r 2^{-s}$ for $\nu$-a.e.\ $y\in Y$. Intersecting over $s\ge 1$ yields $\lim_{N\to\infty}U_N^{(r)}(y)=0$ for $\nu$-a.e.\ $y\in Y$ (for every $r\ge 1$). Combining with the approximation error $|\Delta_n(x)-\Delta_n^{(r)}(x)|$ (bounded uniformly by $C_f 2^{-r}$ under~(a), and in Ces\`aro average by $2k\,2^{-r}$ for all large $r$ under~(b), since $\|g\|_\infty\le 1$) and letting $r\to\infty$ gives $\lim_{N\to\infty}\frac{1}{N}\sum_{n=1}^N\Delta_n(x)g(S^n y)=0$ for $\nu$-a.e.\ $y\in Y$.

Finally, for general $g\in L^1(Y,\nu)$, pick bounded $g_s\in L^\infty(Y,\nu)$ with $\|g-g_s\|_{L^1}\le 2^{-2s}$. Writing $M_*:=\sup_{n,x}|\Delta_n(x)|<\infty$, we have $|\frac{1}{N}\sum_{n=1}^N\Delta_n(x)(g-g_s)(S^n y)|\le M_* A_N(S)(|g-g_s|\circ S)(y)$. Applying Lemma~\ref{lem:maximal}(b) to $S$ and $|g-g_s|\circ S$ at threshold $2^{-s}$ gives exceptional sets $B_s\subseteq Y$ with $\nu(B_s)\le 2^{-s}$. By Borel--Cantelli, for $\nu$-a.e.\ $y\in Y$, $\limsup_{N\to\infty}|\frac{1}{N}\sum_{n=1}^N\Delta_n(x)g(S^n y)|\le M_* 2^{-s}$ for all sufficiently large $s$, hence $=0$.
\end{proof}

\section{Classical Tori: Proof of Theorem~\ref{thm:classical-hilbert}}\label{sec:classical-hilbert}

\begin{proof}[Proof of Theorem~\ref{thm:classical-hilbert}]
If $C_K=0$ or any $f_j=0$, all assertions are trivial; assume $C_K>0$ and $f_j\ne 0$. It suffices to prove both parts for the positive half $H_R^+(x;Q)$ (for the negative half $H_R^-(x;Q)$ in the two-sided invertible case, substitute $m=-n\ge 1$, replacing $P_j(n)$ by $P_j(-m)$, $K(n)$ by $K(-m)$, and $Q(n)$ by $Q(-m)$, which satisfies the identical hypotheses; adding $H_R^+$ and $H_R^-$ yields $H_R$).

Put $B_j:=A_j^T\in M_d(\Z)$ and let $\|\cdot\|_*$, $\Lambda_0>1$, $C_1,C_2>0$, and $N_0(\bxi)=\lceil C_1\log(M(\bxi)+2)+C_2\rceil$ ($M(\bxi):=\max_j\|\xi_j\|_2$) be given by Lemma~\ref{lem:lacunary}. For each $\bxi\in(\Z^d)^k\setminus\{0\}$, define the elementary singular integral
\[
 h_R(\bxi,Q)(x):=\sum_{n=1}^R K(n)\,e(Q(n))\,e(\langle\Xi_{\bxi}(n),x\rangle).
\]

\medskip
\noindent\textbf{Part (a).} Fix $r>2$ and choose the smallest integer $p\ge 2$ with $2p\ge r$. Fix $\bxi\in(\Z^d)^k\setminus\{0\}$ and set $N_0:=N_0(\bxi)$ and $m_0:=\lfloor\log_2 N_0\rfloor\ge 0$ (so $2^{m_0}\le N_0<2^{m_0+1}$). Split $h_R(\bxi,0)=h_R^{\mathrm{near}}(\bxi)+h_R^{\mathrm{far}}(\bxi)$, where $h_R^{\mathrm{near}}(\bxi):=\sum_{n=1}^{\min(R,N_0)}K(n)e(\langle\Xi_{\bxi}(n),x\rangle)$ and $h_R^{\mathrm{far}}(\bxi):=\sum_{n=N_0+1}^R K(n)e(\langle\Xi_{\bxi}(n),x\rangle)$ (empty sum $=0$ for $R\le N_0$).

On the near range, $h_R^{\mathrm{near}}(\bxi)$ is constant for $R\ge N_0$, so its $1$-variation (hence $r$-variation) and its maximal modulus are bounded everywhere on $\T^d$ by
\begin{align*}
 \sup_{R\ge 1}|h_R^{\mathrm{near}}(\bxi)(x)|
 +\big\|(h_R^{\mathrm{near}}(\bxi)(x))_{R\ge 1}\big\|_{\Var^r}
 &\le 2\sum_{n=1}^{N_0}|K(n)|\\
 &\le 2 C_K(1+\log N_0)\le C_3 C_K\log\log(M(\bxi)+16).
\end{align*}
On the far range, for each integer $m\ge m_0$, let $L_m:=\max(N_0,2^m)$ and consider the sequence $a_k^{(m)}(x):=\sum_{n=L_m+1}^{2^m+k}K(n)e(\langle\Xi_{\bxi}(n),x\rangle)$ for $0\le k\le 2^m$ (with empty sum $=0$ whenever $2^m+k\le L_m$; note $a_0^{(m)}=0$ and $a_{2^m}^{(m)}=h_{2^{m+1}}^{\mathrm{far}}(\bxi)-h_{L_m}^{\mathrm{far}}(\bxi)$). Every dyadic increment $\Delta_{s,u}^{(m)}=a_{u2^{m-s}}^{(m)}-a_{(u-1)2^{m-s}}^{(m)}$ ($0\le s\le m$, $1\le u\le 2^s$) is a sum of at most $2^{m-s}$ consecutive lacunary terms in $(N_0,2^{m+1}]$ (all with $n>N_0\ge 1$, so $|K(n)|\le C_K 2^{-m}$), whose $\ell^2$-weight satisfies $\sigma_{s,u}^2\le C_K^2 2^{m-s}\cdot 2^{-2m}=C_K^2 2^{-(m+s)}$. By Lemma~\ref{lem:sidon-conc}(b)(i) (with $\Theta=0$) and H\"older's inequality ($\|\cdot\|_{L^r}\le\|\cdot\|_{L^{2p}}$),
\[
 \E_m\big[|\Delta_{s,u}^{(m)}|^r\big] \le \big(\sqrt{p K_p}\,C_K 2^{-(m+s)/2}\big)^r = (C_{r,\Lambda_0}C_K)^r 2^{-(m+s)r/2}.
\]
Applying Lemma~\ref{lem:tree-vr} to $(a_k^{(m)})_{k=0}^{2^m}$ and taking expectation yields
\[
 \E_m\!\left[\big\|(a_k^{(m)})_{k=0}^{2^m}\big\|_{\Var^r}^r\right]
 \le 2^{r-1} A_r (C_{r,\Lambda_0}C_K)^r 2^{-m r/2}\sum_{s=0}^m (s+1)^r 2^{-s(r/2-1)}
 \le C'_{r,\Lambda_0}\,C_K^r\,2^{-m r/2},
\]
because $r/2-1>0$ makes the $s$-series converge to a finite constant depending only on $r$. Taking $r$-th roots via Jensen's inequality gives
\begin{equation}\label{eq:block-vr}
 \E_m\!\left[\big\|(h_R^{\mathrm{far}}(\bxi))_{R=L_m}^{2^{m+1}}\big\|_{\Var^r}\right]
 \le \left(\E_m\!\left[\big\|(h_R^{\mathrm{far}}(\bxi))_{R=L_m}^{2^{m+1}}\big\|_{\Var^r}^r\right]\right)^{1/r}
 \le C''_{r,\Lambda_0}\,C_K\,2^{-m/2}.
\end{equation}
Similarly, by Lemma~\ref{lem:sidon-conc}(b)(i) at $p=1$, $\|h_{2^{m+1}}^{\mathrm{far}}(\bxi)-h_{L_m}^{\mathrm{far}}(\bxi)\|_{L^2}\le\sqrt{K_1}\,C_K 2^{-m/2}$.

Now combine blocks: for any strictly increasing partition $1\le R_0<R_1<\cdots<R_J$, every step $[R_{j-1},R_j]$ with $R_j>N_0$ either lies inside a single dyadic interval $[L_m,2^{m+1}]$ or crosses from $R_{j-1}\in[L_{m_1},2^{m_1+1}]$ (with $R_{j-1}$ replaced by $N_0$ if $R_{j-1}<N_0$) to $R_j\in[L_{m_2},2^{m_2+1}]$ ($m_1<m_2$). Writing $h_{R_j}^{\mathrm{far}}-h_{R_{j-1}}^{\mathrm{far}}=(h_{2^{m_1+1}}^{\mathrm{far}}-h_{R_{j-1}}^{\mathrm{far}})+\sum_{m=m_1+1}^{m_2-1}(h_{2^{m+1}}^{\mathrm{far}}-h_{2^m}^{\mathrm{far}})+(h_{R_j}^{\mathrm{far}}-h_{2^{m_2}}^{\mathrm{far}})$, applying the $\ell^r$ triangle inequality to these three parts, and using $\|\cdot\|_{\ell^r}\le\|\cdot\|_{\ell^1}$ across blocks (noting each block is entered from the left at most once, exited to the right at most once, and traversed in full at most once) yields
\[
 \big\|(h_R^{\mathrm{far}}(\bxi))_{R\ge 1}\big\|_{\Var^r}
 \le 2\sum_{m=m_0}^\infty \big\|(h_R^{\mathrm{far}}(\bxi))_{R=L_m}^{2^{m+1}}\big\|_{\Var^r}
 + \sum_{m=m_0}^\infty \big|h_{2^{m+1}}^{\mathrm{far}}(\bxi)-h_{L_m}^{\mathrm{far}}(\bxi)\big|,
\]
and identically $\sup_{R\ge 1}|h_R^{\mathrm{far}}(\bxi)|\le\sum_{m=m_0}^\infty\big(\|(h_R^{\mathrm{far}}(\bxi))_{R=L_m}^{2^{m+1}}\|_{\Var^r}+|h_{2^{m+1}}^{\mathrm{far}}(\bxi)-h_{L_m}^{\mathrm{far}}(\bxi)|\big)$. Taking $L^1$ norms (and $L^2$ norms for the maximal function, using $\|\cdot\|_{L^2}\le\|\cdot\|_{L^r}$ on~\eqref{eq:block-vr}) and summing $\sum_{m=m_0}^\infty 2^{-m/2}\le 4$ gives
\begin{align*}
 \E_m\!\left[\big\|(h_R(\bxi,0))_{R\ge 1}\big\|_{\Var^r}\right]
 &+ \left\|\sup_{R\ge 1}|h_R(\bxi,0)|\right\|_{L^2}\\
 &\le C_4\,C_K\,\log\log(M(\bxi)+16)
\end{align*}
with $C_4=C_4(r,d,k,\bA,\bP)$ completely independent of $\bxi$. Moreover, for each $\bxi$, the tail $\sup_{R\ge 2^{m_1}}|h_R(\bxi,0)-h_{2^{m_1}}(\bxi,0)|$ has $L^2$-norm $O(2^{-m_1/2})\to 0$, so $h_R(\bxi,0)$ converges $m$-a.e.\ and in $L^2$ as $R\to\infty$.

Finally, observe that $\log\log(\max_{1\le j\le k}\|\xi_j\|_2+16)\le\sum_{j=1}^k\log\log(\|\xi_j\|_2+16)$ and $\log\log(\|\xi_j\|_2+16)>1$, whence
\begin{equation}\label{eq:loglog-submult}
 \sum_{\bxi\in(\Z^d)^k\setminus\{0\}}\Big(\prod_{j=1}^k|\widehat{f}_j(\xi_j)|\Big)\log\log(M(\bxi)+16) \le k\prod_{j=1}^k\|f_j\|_{\log\log}<\infty.
\end{equation}
Summing the triangle inequality for $\|\cdot\|_{\Var^r}$, $\sup_{R\ge 1}|\cdot|$, and $L^2$-Cauchy tails over $\bxi\ne 0$ (weighted by $\prod_{j=1}^k|\widehat{f}_j(\xi_j)|$) establishes both the $L^2$ maximal bound, the $L^1$ $r$-variation bound, and $m$-a.e.\ and $L^2$ convergence of $H_R^+(x;0)$. When $K$ is odd and $(\bA^T;\bP)$ is two-sided spectrally separated, $\sum_{1\le|n|\le R}K(n)\prod_{j=1}^k\int f_j\,dm=0$ identically, so the raw principal-value sum equals $H_R(x;0)$ everywhere.

\medskip
\noindent\textbf{Part (b).} Fix $D\ge 0$. Set $C_0:=\max\big(1,\frac{16(kd+2)}{c_{\Lambda_0}}\big)$ (with $c_{\Lambda_0}$ from Lemma~\ref{lem:sidon-conc}(b)(ii)), and for each $\bxi\in(\Z^d)^k\setminus\{0\}$ define the \emph{quartic-logarithmic frequency horizon}
\[
 H(\bxi):=\max\!\Big(N_0(\bxi),\;\big\lceil\big(C_0\log(M(\bxi)+16)\big)^4\big\rceil\Big) \ge 2.
\]
Define the minimal dyadic block index $r_0(\bxi):=\lceil\log_2 H(\bxi)\rceil\ge 1$, so $2^{r_0(\bxi)}\ge H(\bxi)$ and therefore for every $r\ge r_0(\bxi)$,
\begin{equation}\label{eq:quartic-horizon}
 2^{r/4}\ge C_0\log(M(\bxi)+16).
\end{equation}
On the near range $1\le n\le 2^{r_0(\bxi)}$, the harmonic bound is
\begin{equation}\label{eq:near-quartic}
 \sum_{n=1}^{2^{r_0(\bxi)}}|K(n)|\le C_K\big(1+\log(2H(\bxi))\big)\le C_5 C_K\log\log(M(\bxi)+16)
\end{equation}
(since $\log((\log(M+16))^4)=4\log\log(M+16)$).

On each far-range dyadic block $r\ge r_0(\bxi)$, set $\eta_r:=C_K 2^{-r/4}$ and define the block oscillation
\[
 B_{\bxi,r}^{(D)}(x):=\sup_{2^r\le R_1\le R_2<2^{r+1}}\sup_{Q\in\R_D[n]}\left|\sum_{n=R_1}^{R_2}K(n)\,e(Q(n))\,e(\langle\Xi_{\bxi}(n),x\rangle)\right|
\]
(strictly $\BB$-measurable by continuity in the coefficients of $Q$ and density of $\Q_D[n]$ in $\R_D[n]$). Let $\mathcal{N}_r:=\mathcal{N}_{D,2^{r+1},\delta_r}$ be the polynomial net of Lemma~\ref{lem:poly-net} with $\delta_r:=\frac{1}{4}\cdot 2^{-r/4}\in(0,1)$, so $|\mathcal{N}_r|\le(1+16\pi(D+1)2^{r/4}2^{(r+1)D})^{D+1}\le\exp(C_D(r+1))$. For any $Q\in\R_D[n]$, picking $\widetilde{Q}\in\mathcal{N}_r$ yields
\[
 \left|\sum_{n=R_1}^{R_2}K(n)\big(e(Q(n))-e(\widetilde{Q}(n))\big)e(\langle\Xi_{\bxi}(n),x\rangle)\right|
 \le \delta_r\sum_{n=2^r}^{2^{r+1}-1}\frac{C_K}{n}\le C_K\delta_r=\frac{1}{4}\eta_r.
\]
Writing $\sum_{n=R_1}^{R_2}=\sum_{n=2^r}^{R_2}-\sum_{n=2^r}^{R_1-1}$, the event $\{B_{\bxi,r}^{(D)}>\eta_r\}$ is contained in the union over $\widetilde{Q}\in\mathcal{N}_r$ and $R\in[2^r,2^{r+1})$ of the events
\[
 \left\{\left|\sum_{n=2^r}^R K(n)\,e(\widetilde{Q}(n))\,e(\langle\Xi_{\bxi}(n),x\rangle)\right|>\frac{3}{8}\eta_r\right\}.
\]
Each such partial sum is a lacunary sum (since $2^r\ge H(\bxi)\ge N_0(\bxi)$) with $\ell^2$-weight $\sigma^2\le\sum_{n=2^r}^{2^{r+1}-1}C_K^2 n^{-2}\le C_K^2 2^{-r}$. At threshold $\lambda=\frac{3}{8}\eta_r=\frac{3}{8}C_K 2^{-r/4}$, we have $u=\lambda^2/\sigma^2\ge\frac{9}{64}2^{r/2}$; since $u\mapsto u/\log(4+u)$ is increasing on $(0,\infty)$, for all $r\ge r_*(D)$ (chosen depending only on $D,\Lambda_0$ so that $\frac{u}{\log(4+u)}\ge\frac{1}{4}2^{r/4}$ and $\frac{c_{\Lambda_0}}{16}2^{r/4}\ge C_D(r+1)+r$), Lemma~\ref{lem:sidon-conc}(b)(ii) (with $\Theta=0$) and~\eqref{eq:quartic-horizon} give
\begin{align}
 m\big(B_{\bxi,r}^{(D)}>\eta_r\big)
 &\le |\mathcal{N}_r|\cdot 2^r\cdot C_{\Lambda_0}\exp\!\left(-\frac{c_{\Lambda_0}}{4}2^{r/4}\right)\nonumber\\
 &\le C_{\Lambda_0}\exp\!\left(-\frac{c_{\Lambda_0}}{8}2^{r/4}\right)\exp\!\left(-\frac{c_{\Lambda_0}}{16}2^{r/4}\right)\exp\!\left(C_D(r+1)+r-\frac{c_{\Lambda_0}}{16}2^{r/4}\right)\nonumber\\
 &\le C_{\Lambda_0}\,(M(\bxi)+16)^{-2(kd+2)}\exp\!\left(-\frac{c_{\Lambda_0}}{16}2^{r/4}\right),\label{eq:carleson-tail}
\end{align}
since $\frac{c_{\Lambda_0}}{8}2^{r/4}\ge\frac{c_{\Lambda_0}}{8}C_0\log(M(\bxi)+16)\ge 2(kd+2)\log(M(\bxi)+16)$.

Summing~\eqref{eq:carleson-tail} over all $\bxi\in(\Z^d)^k\setminus\{0\}$ and all $r\ge\max(r_0(\bxi),r_*(D))$ converges absolutely (as $\sum_{\bxi\ne 0}(M(\bxi)+16)^{-2(kd+2)}<\infty$). By Borel--Cantelli, there exists a full-measure set $X_D\subseteq\T^d$ such that for every $x\in X_D$, there exists $r_1(x,D)\ge r_*(D)$ such that $B_{\bxi,r}^{(D)}(x)\le\eta_r=C_K 2^{-r/4}$ simultaneously for \emph{all} $\bxi\in(\Z^d)^k\setminus\{0\}$ and \emph{all} $r\ge\max(r_0(\bxi),r_1(x,D))$. Set $X_0:=\bigcap_{D=0}^\infty X_D$ ($m(X_0)=1$).

Now fix $x\in X_0$, $D\ge 0$, and $\varepsilon>0$. Pick $R_*\ge 2^{r_1(x,D)}$ large enough that $C_K\sum_{r:2^{r+1}>R_*}2^{-r/4}\cdot\prod_{j=1}^k\|f_j\|_W<\varepsilon/2$ and, using~\eqref{eq:loglog-submult} and~\eqref{eq:near-quartic},
\[
 \sum_{\bxi\ne 0:\,2^{r_0(\bxi)}>R_*}\Big(\prod_{j=1}^k|\widehat{f}_j(\xi_j)|\Big)\,C_5 C_K\log\log(M(\bxi)+16)<\frac{\varepsilon}{2}.
\]
For any $R_*\le R_1\le R_2$ and any $Q\in\R_D[n]$:
\begin{itemize}[leftmargin=1.8em]
 \item if $2^{r_0(\bxi)}\le R_*$, then $[R_1+1,R_2]$ lies entirely in the far range $r\ge\max(r_0(\bxi),r_1(x,D))$, so
 \[
  \left|\sum_{n=R_1+1}^{R_2}K(n)e(Q(n))e(\langle\Xi_{\bxi}(n),x\rangle)\right|
  \le \sum_{r:2^{r+1}>R_*}B_{\bxi,r}^{(D)}(x)
  \le C_K\sum_{r:2^{r+1}>R_*}2^{-r/4};
 \]
 \item if $2^{r_0(\bxi)}>R_*$, splitting at $2^{r_0(\bxi)}$ bounds the sum by
 \[
  C_5 C_K\log\log(M(\bxi)+16)+C_K\sum_{r:2^{r+1}>R_*}2^{-r/4}.
 \]
\end{itemize}
Multiplying by $\prod_{j=1}^k|\widehat{f}_j(\xi_j)|$ and summing over $\bxi\ne 0$ gives
\[
 \sup_{R_2\ge R_1\ge R_*}\sup_{Q\in\R_D[n]}\big|H_{R_2}^+(x;Q)-H_{R_1}^+(x;Q)\big|<\varepsilon,
\]
proving uniform Cauchy convergence. Finiteness $\sup_{R\ge 1}\sup_{Q\in\R_D[n]}|H_R^+(x;Q)|<\infty$ follows immediately from uniform Cauchy convergence plus the trivial finite bound $\sup_{1\le R\le R_*}\sup_Q|H_R^+(x;Q)|\le 2C_K(1+\log R_*)\prod_{j=1}^k\|f_j\|_W$.
\end{proof}

\section{Noncommutative Quantum Tori: Proofs of Theorems~\ref{thm:quantum-uww} and~\ref{thm:quantum-hilbert}}\label{sec:quantum}

Observe first how products of shifted Weyl unitaries collapse in $\MM_\Theta$. For any $\bxi=(\xi_1,\ldots,\xi_k)\in(\Z^d)^k$ and $n\in\Z$, applying the Weyl product rule~\eqref{eq:weyl-relations} repeatedly to $\alpha_{A_j}^{P_j(n)}(U_{\xi_j})=U_{A_j^{P_j(n)}\xi_j}$ gives
\begin{equation}\label{eq:quantum-prod}
 \prod_{j=1}^k \alpha_{A_j}^{P_j(n)}(U_{\xi_j})=\zeta_{\bxi}(n)\,U_{\Xi_{\bxi}(n)},
 \qquad
 \Xi_{\bxi}(n):=\sum_{j=1}^k A_j^{P_j(n)}\xi_j\in\Z^d,
\end{equation}
where $\zeta_{\bxi}(n):=\prod_{1\le i<j\le k}e(\frac{1}{2}\langle\Theta A_i^{P_i(n)}\xi_i,A_j^{P_j(n)}\xi_j\rangle)\in\T$ is a deterministic complex scalar of modulus $1$ (with $\zeta_{\mathbf{0}}(n)=1$ and $U_0=\1$). Consequently, for all $x_1,\ldots,x_k\in\AAcal_W(\T_\Theta^d)$,
\begin{equation}\label{eq:quantum-expand}
 Y_n=\prod_{j=1}^k\alpha_{A_j}^{P_j(n)}(x_j)-\prod_{j=1}^k\tau(x_j)\,\1
 =\sum_{\bxi\in(\Z^d)^k\setminus\{0\}}\Big(\prod_{j=1}^k\widehat{x}_j(\xi_j)\Big)\zeta_{\bxi}(n)\,U_{\Xi_{\bxi}(n)},
\end{equation}
converging absolutely in operator norm $\|\cdot\|_\infty$, uniformly in $n\in\Z$. Because $|\zeta_{\bxi}(n)|=1$, the phase $\zeta_{\bxi}(n)$ absorbs into the scalar coefficients $c_n$ in Lemma~\ref{lem:sidon-conc}(b) without changing $|c_n|$.

\begin{proof}[Proof of Theorem~\ref{thm:quantum-uww}]
Let $\|\cdot\|_*$, $\Lambda_0>1$, $C_1,C_2>0$, and $N_0(\bxi)=\lceil C_1\log(M(\bxi)+2)+C_2\rceil$ be given by Lemma~\ref{lem:lacunary} applied to $(\bA;\bP)$, and let $C_{\Lambda_0},c_{\Lambda_0}>0$ be given by Lemma~\ref{lem:sidon-conc}(b)(ii).

\medskip
\noindent\textbf{Part (a).} Fix $\varepsilon>0$. Enumerate $(\Z^d)^k\setminus\{0\}=\{\bxi^{(1)},\bxi^{(2)},\ldots\}$ and assign each pair $(\bxi^{(m)},D)$ ($m\ge 1$, $D\ge 0$) the trace budget $\varepsilon_{m,D}:=\varepsilon 2^{-m-D-3}$. Fix $\bxi=\bxi^{(m)}$ and $D\ge 0$, and put $S_N(\bxi,Q):=\frac{1}{N}\sum_{n=1}^N e(Q(n))\zeta_{\bxi}(n)U_{\Xi_{\bxi}(n)}\in\MM_\Theta$. As in Theorem~\ref{thm:classical-uww}(a), set $\eta_{N,D}:=B_D N^{-1/2}\log N$, let $\mathcal{N}_N:=\mathcal{N}_{D,N,\min(1,\eta_{N,D}/2)}$ (Lemma~\ref{lem:poly-net}), and choose $B_D\ge 4$ so large that for every $N\ge\max(2,N_0(\bxi)+1)$ and every $\widetilde{Q}\in\mathcal{N}_N$, Lemma~\ref{lem:sidon-conc}(b)(ii) applied to the lacunary tail $\frac{1}{N}\sum_{n=N_0(\bxi)+1}^N e(\widetilde{Q}(n))\zeta_{\bxi}(n)U_{\Xi_{\bxi}(n)}$ at threshold $\eta_{N,D}/2$ yields $e_{N,\widetilde{Q}}\in\PP(\MM_\Theta)$ with two-sided operator norm $\le\eta_{N,D}/2$ and $\tau(\1-e_{N,\widetilde{Q}})\le C_{\Lambda_0}N^{-(D+1)(D+2)-4}$. Setting $p_{\bxi,D,N}:=\bigwedge_{\widetilde{Q}\in\mathcal{N}_N}e_{N,\widetilde{Q}}$ gives $\tau(\1-p_{\bxi,D,N})\le C_D' N^{-4}$ (by Lemma~\ref{lem:sidon-conc}(a)) and
\[
 \sup_{Q\in\R_D[n]}\max\big\{\|S_N(\bxi,Q)p_{\bxi,D,N}\|_\infty,\;\|p_{\bxi,D,N}S_N(\bxi,Q)\|_\infty\big\}\le\frac{N_0(\bxi)}{N}+\eta_{N,D}.
\]
Pick $N_1(m,D)\ge\max(2,N_0(\bxi)+1)$ so that $\sum_{N=N_1(m,D)}^\infty C_D' N^{-4}<\varepsilon_{m,D}$, and define
\[
 e_0:=\bigwedge_{m=1}^\infty\bigwedge_{D=0}^\infty\bigwedge_{N=N_1(m,D)}^\infty p_{\bxi^{(m)},D,N}\in\PP(\MM_\Theta).
\]
By Lemma~\ref{lem:sidon-conc}(a), $\tau(\1-e_0)<\sum_{m,D}\varepsilon 2^{-m-D-3}=\varepsilon/4<\varepsilon$. On $e_0$, for every $\bxi\ne 0$ and $D\ge 0$, $\sup_{Q\in\R_D[n]}\max\{\|S_N(\bxi,Q)e_0\|_\infty,\|e_0 S_N(\bxi,Q)\|_\infty\}=O_{\bxi,D,e_0}(N^{-1/2}\log N)$ for all $N\ge 2$ (absorbing finitely many $2\le N<N_1$ into the constant). By finite linearity this gives the $O(N^{-1/2}\log N)$ rate for all $x_1,\ldots,x_k\in\AAcal_{\mathrm{trig}}(\T_\Theta^d)$, and by absolute norm convergence of~\eqref{eq:quantum-expand} it gives simultaneous all-degree two-sided a.u.\ convergence for all $x_1,\ldots,x_k\in\AAcal_W(\T_\Theta^d)$ on the single projection $e_0$.

\medskip
\noindent\textbf{Part (b).} Assume $P_j(n)=c_j n$ ($c_j\in\Z\setminus\{0\}$), let $x_1,x_k\in\MM_\Theta$ and $x_2,\ldots,x_{k-1}\in\AAcal_W(\T_\Theta^d)$, and by homogeneity assume $\|x_j\|_\infty\le 1$ ($j=1,k$) and $\|x_j\|_W\le 1$ ($2\le j\le k-1$). Fix $\varepsilon>0$, and let $e_0\in\PP(\MM_\Theta)$ with $\tau(\1-e_0)<\varepsilon/4$ be the projection from Part~(a).

For each integer $r\ge 1$, put $\eta_r:=2^{-r}$. For each interior index $2\le j\le k-1$, pick $g_{j,r}\in\AAcal_{\mathrm{trig}}(\T_\Theta^d)$ with $\|x_j-g_{j,r}\|_W\le\frac{\eta_r}{8k}$ and $\|g_{j,r}\|_\infty\le\|g_{j,r}\|_W\le 1$. For the outer indices $j\in\{1,k\}$, convolving the Fourier series of $x_j$ with the $d$-dimensional nonnegative Fej\'er multipliers $K_{M_r}(\xi):=\prod_{a=1}^d\max(0,1-\frac{|\xi_a|}{M_r+1})$ (specifically, define $g_{j,r}:=\sum_{\xi\in\Z^d}K_{M_r}(\xi)\widehat{x}_j(\xi)U_\xi=\int_{\T^d}\Phi_t(x_j)k_{M_r}(t)\,dt$, where $\Phi_t(U_\xi):=e(\langle\xi,t\rangle)U_\xi$ is the gauge $*$-automorphism implemented by the diagonal unitary $(D_t\psi)(\eta):=e(\langle\eta,t\rangle)\psi(\eta)$ on $\ell^2(\Z^d)$ and $k_{M_r}(t)\ge 0$ is the classical Fej\'er kernel of integral $1$) guarantees $g_{j,r}\in\AAcal_{\mathrm{trig}}(\T_\Theta^d)$, $\|g_{j,r}\|_\infty\le\|x_j\|_\infty\le 1$, $\tau(g_{j,r})=\tau(x_j)$, and $\|x_j-g_{j,r}\|_2\to 0$ as $M_r\to\infty$ (since $K_{M_r}(\xi)\to 1$ pointwise and $0\le K_{M_r}\le 1$). Choose $M_r$ so large that $\delta_r:=\max_{j\in\{1,k\}}\|x_j-g_{j,r}\|_2$ satisfies $\frac{64\delta_r^2}{\eta_r^2}<\varepsilon 2^{-r-3}$ (if $k=1$, only $j=1$ appears; if $\Theta=0$, we take $g_{j,r}$ with $\|x_j-g_{j,r}\|_2\le\delta_r$ for all $1\le j\le k$ and $\frac{64k^3\delta_r^2}{\eta_r^2}<\varepsilon 2^{-r-3}$).

Write $u_{j,r}:=x_j-g_{j,r}$ ($1\le j\le k$; note $\tau(u_{1,r})=\tau(u_{k,r})=0$, while $|\tau(u_{j,r})|\le\|u_{j,r}\|_W\le\frac{\eta_r}{8k}$ for $2\le j\le k-1$). Telescope $Y_n-Y_n^{(r)}$ across $j=1,\ldots,k$:
\[
 Y_n-Y_n^{(r)}=\mathcal{E}_{n,r}^{\mathrm{left}}+\mathcal{E}_{n,r}^{\mathrm{int}}+\mathcal{E}_{n,r}^{\mathrm{right}},
\]
where:
\begin{itemize}[leftmargin=1.8em]
 \item $\mathcal{E}_{n,r}^{\mathrm{left}}:=\alpha_{A_1}^{c_1 n}(u_{1,r})\cdot\prod_{j=2}^k\alpha_{A_j}^{c_j n}(g_{j,r})$ (with the product on the right having norm $\le 1$; absent when $k\ge 2$ only if $u_{1,r}=0$);
 \item $\mathcal{E}_{n,r}^{\mathrm{right}}:=\Big(\prod_{j=1}^{k-1}\alpha_{A_j}^{c_j n}(x_j)\Big)\cdot\alpha_{A_k}^{c_k n}(u_{k,r})$ (when $k\ge 2$, with the product on the left having norm $\le 1$; absent when $k=1$);
 \item $\|\mathcal{E}_{n,r}^{\mathrm{int}}\|_\infty\le 2\sum_{j=2}^{k-1}\|u_{j,r}\|_W\le\frac{\eta_r}{4}$ uniformly in $n$ (absent when $k\le 2$).
\end{itemize}
Set $\Phi_j:=\alpha_{A_j}^{c_j}\in\operatorname{Aut}(\MM_\Theta,\tau)$. Applying Lemma~\ref{lem:maximal}(c) to $\Phi_1$ on $\Phi_1(u_{1,r}u_{1,r}^*)$ at level $\lambda:=(\eta_r/4)^2$ (using $\tau(\Phi_1(u_{1,r}u_{1,r}^*))=\|u_{1,r}\|_2^2\le\delta_r^2$, trace loss $\le\frac{4\delta_r^2}{\eta_r^2/16}=\frac{64\delta_r^2}{\eta_r^2}<\varepsilon 2^{-r-3}$) yields $e_{r,\mathrm{left}}\in\PP(\MM_\Theta)$ with $e_{r,\mathrm{left}}A_N(\Phi_1)(\Phi_1(u_{1,r}u_{1,r}^*))e_{r,\mathrm{left}}\le(\eta_r/4)^2 e_{r,\mathrm{left}}$ for all $N\ge 1$. Symmetrically (when $k\ge 2$), Lemma~\ref{lem:maximal}(c) on $\Phi_k(u_{k,r}^*u_{k,r})$ yields $e_{r,\mathrm{right}}\in\PP(\MM_\Theta)$ with $\tau(\1-e_{r,\mathrm{right}})<\varepsilon 2^{-r-3}$ (when $k=1$, apply Lemma~\ref{lem:maximal}(c) to both $\Phi_1(u_{1,r}u_{1,r}^*)$ and $\Phi_1(u_{1,r}^*u_{1,r})$ so both sides are controlled). By Lemma~\ref{lem:maximal}(a), for every $N\ge 1$ and every $Q\in\R[n]$ simultaneously,
\begin{equation}\label{eq:outer-edge-yeadon}
 \left\|e_{r,\mathrm{left}}\Big(\frac{1}{N}\sum_{n=1}^N e(Q(n))\mathcal{E}_{n,r}^{\mathrm{left}}\Big)\right\|_\infty\le\frac{\eta_r}{4},
 \qquad
 \left\|\Big(\frac{1}{N}\sum_{n=1}^N e(Q(n))\mathcal{E}_{n,r}^{\mathrm{right}}\Big)e_{r,\mathrm{right}}\right\|_\infty\le\frac{\eta_r}{4}.
\end{equation}
Setting $e:=e_0\wedge\bigwedge_{r=1}^\infty(e_{r,\mathrm{left}}\wedge e_{r,\mathrm{right}})\in\PP(\MM_\Theta)$ gives $\tau(\1-e)<\varepsilon/4+\varepsilon/4<\varepsilon$ (by Lemma~\ref{lem:sidon-conc}(a)) and, for every $D\ge 0$ and every $r\ge 1$,
\[
 \limsup_{N\to\infty}\sup_{Q\in\R_D[n]}\left\|e\Big(\frac{1}{N}\sum_{n=1}^N e(Q(n))Y_n\Big)e\right\|_\infty
 \le \frac{\eta_r}{4}+\frac{\eta_r}{4}+\frac{\eta_r}{4}+0<\eta_r=2^{-r}.
\]
(When $\Theta=0$, $\MM_0$ is commutative, so applying Lemma~\ref{lem:maximal}(c) to every $\Phi_j$ ($1\le j\le k$) on $\Phi_j(u_{j,r}^*u_{j,r})$ at level $(\eta_r/(4k))^2$ and intersecting gives $e_{r,\mathrm{comm}}$ with $\tau(\1-e_{r,\mathrm{comm}})<\varepsilon 2^{-r-2}$ controlling all $k$ terms on both sides.) Letting $r\to\infty$ proves Part~(b) (and two-sided convergence when $x_j\in\AAcal_W$, $k=1$, or $\Theta=0$).

\medskip
\noindent\textbf{Part (c).} Construct the universal projection $e\in\PP(\MM_\Theta)$ with $\tau(\1-e)<\varepsilon/2<\varepsilon$ completely independent of $(\NN,\sigma),\Psi,y,\delta$: under~(a), take $e:=e_0$ with finite truncations $g_{j,r}\in\AAcal_{\mathrm{trig}}(\T_\Theta^d)$ satisfying $\|Y_n-Y_n^{(r)}\|_\infty\le\eta_r/4$ uniformly in $n$; under~(b), take $e$ and the Fej\'er approximants $g_{j,r}\in\AAcal_{\mathrm{trig}}(\T_\Theta^d)$ together with the outer-edge Yeadon projections $e_{r,\mathrm{left}},e_{r,\mathrm{right}}$ (or $e_{r,\mathrm{comm}}$ when $\Theta=0$) from Part~(b). In particular, for every $r\ge 1$ there exists $C_r>0$ such that for all $N\ge 2$,
\begin{equation}\label{eq:univ-q-rate}
 \sup_{\theta\in\T}\max\left\{\left\|\Big(\frac{1}{N}\sum_{n=1}^N e(n\theta)Y_n^{(r)}\Big)e\right\|_\infty,\;\left\|e\Big(\frac{1}{N}\sum_{n=1}^N e(n\theta)Y_n^{(r)}\Big)\right\|_\infty\right\}\le C_r N^{-1/2}\log N.
\end{equation}
Now let $(\NN,\sigma)$, $\Psi:\NN\to\NN$ (normal sub-tracial Schwarz contraction: $\Psi(z)^*\Psi(z)\le\Psi(z^*z)$, so $\|\Psi(z)\|_2^2\le\sigma(\Psi(z^*z))\le\|z\|_2^2$ extends $\Psi$ to a contraction on $\HH:=L^2(\NN,\sigma)$), $y\in L^2(\NN,\sigma)$, and $\delta>0$ be arbitrary. Set $R_N:=\frac{1}{N}\sum_{n=1}^N Y_n\otimes\Psi^n(y)$ and $S_N^{(r)}:=\frac{1}{N}\sum_{n=1}^N Y_n^{(r)}\otimes\Psi^n(y)$.

\emph{Case 1: $y\in\NN$ bounded ($\|y\|_\infty\le 1$).} Note $\|Y_n^{(r)}\|_\infty\le M_*:=\max\big(1,\sup_r(2\prod_j\|g_{j,r}\|_\infty)\big)<\infty$. By Lemma~\ref{lem:sznagy} and~\eqref{eq:univ-q-rate}, for all $N\ge 2$,
\[
 \max\big\{\|S_N^{(r)}(e\otimes\1_\NN)\|_{L^2(\tau\otimes\sigma)}^2,\;\|(e\otimes\1_\NN)S_N^{(r)}\|_{L^2(\tau\otimes\sigma)}^2\big\}
 \le C_r^2\|y\|_2^2\,N^{-1}(\log N)^2.
\]
Choose the lacunary sequence $N_{r,m}:=\lfloor(1+\frac{\eta_r}{8M_*})^m\rfloor$ ($m\ge 1$). Since $\sum_{m=1}^\infty N_{r,m}^{-1}(\log N_{r,m})^2<\infty$, pick $m_1(r)\ge 1$ with $N_{r,m_1(r)}\ge 2$ so large that $\frac{2}{\eta_r^2/64}\sum_{m=m_1(r)}^\infty C_r^2\|y\|_2^2 N_{r,m}^{-1}(\log N_{r,m})^2<\delta 2^{-r-2}$ and $2M_*\frac{N_{r,m+1}-N_{r,m}}{N_{r,m}}<\frac{3\eta_r}{8}$ for all $m\ge m_1(r)$. Define
\[
 F_{r,m}:=\1_{[0,\eta_r^2/64]}\big(|S_{N_{r,m}}^{(r)}(e\otimes\1_\NN)|^2\big)\wedge\1_{[0,\eta_r^2/64]}\big(|((e\otimes\1_\NN)S_{N_{r,m}}^{(r)})^*|^2\big)\in\PP(\MM_\Theta\ot\NN),
\]
and set $F:=\bigwedge_{r=1}^\infty\bigwedge_{m=m_1(r)}^\infty F_{r,m}$, $E:=(e\otimes\1_\NN)\wedge F$. By Markov's inequality and Lemma~\ref{lem:sidon-conc}(a), $(\tau\otimes\sigma)(\1-F)<\delta/2<\delta$ and $(\tau\otimes\sigma)(\1-E)<\varepsilon+\delta$. For every $N\in[N_{r,m},N_{r,m+1})$ ($m\ge m_1(r)$), comparison with $N_{r,m}$ gives $\max\{\|S_N^{(r)}E\|_\infty,\|E S_N^{(r)}\|_\infty\}<\frac{3\eta_r}{8}+\frac{\eta_r}{8}=\frac{\eta_r}{2}$. Meanwhile, because $\|\Psi^n(y)\|_\infty\le\|y\|_\infty\le 1$, under~(a) the norm bound $\|Y_n-Y_n^{(r)}\|_\infty\le\eta_r/4$ gives $\max\{\|R_N E\|_\infty,\|E R_N\|_\infty\}\le\frac{\eta_r}{2}+\frac{\eta_r}{4}<\eta_r$; under~(b), Lemma~\ref{lem:maximal}(a) in $\MM_\Theta\ot\NN$ with the outer-edge Yeadon projections $e_{r,\mathrm{left}}\otimes\1_\NN, e_{r,\mathrm{right}}\otimes\1_\NN$ bounds the left and right remainder averages by $\le\eta_r/4$ each, and the interior remainder by $\le\eta_r/4$, yielding $\|E R_N E\|_\infty\le\frac{\eta_r}{2}+\frac{\eta_r}{4}+\frac{\eta_r}{4}+\frac{\eta_r}{4}=\frac{5}{4}\eta_r$ for all $N\ge N_{r,m_1(r)}$ (and $\max\{\|R_N E\|_\infty,\|E R_N\|_\infty\}\le\eta_r$ whenever $k=1$ or $\Theta=0$, since every $\Phi_j^n(u_{j,r})\otimes\1_\NN$ commutes with the accompanying factor in $\MM_0\ot\NN$ even for noncommutative $\NN$). Letting $r\to\infty$ proves Case~1.

\emph{Case 2: General $y\in L^2(\NN,\sigma)$.} Pick $y_s\in\NN$ ($s\ge 1$) with $\|y-y_s\|_2\le 2^{-3s}$, and decompose $y-y_s=\sum_{\ell=1}^\infty z_{s,\ell}$ in $L^2(\NN,\sigma)$ with $z_{s,\ell}\in\NN$, $\|z_{s,1}\|_2\le 2\|y-y_s\|_2$, and $\|z_{s,\ell}\|_2\le 2^{-2\ell}\|y-y_s\|_2$ ($\ell\ge 2$). Putting $M_0:=\sup_n\|Y_n\|_\infty<\infty$, Lemma~\ref{lem:maximal}(a) and the Schwarz property $\Psi^n(z)^*\Psi^n(z)\le\Psi^n(z^*z)$ give
\[
 \Big(\frac{1}{N}\sum_{n=1}^N Y_n\otimes\Psi^n(z_{s,\ell})\Big)^*\Big(\frac{1}{N}\sum_{n=1}^N Y_n\otimes\Psi^n(z_{s,\ell})\Big)
 \le M_0^2\,\1_{\MM_\Theta}\otimes A_N(\Psi)\big(\Psi(z_{s,\ell}^*z_{s,\ell})\big),
\]
and symmetrically on the left with $\Psi(z_{s,\ell}z_{s,\ell}^*)$. Applying Lemma~\ref{lem:maximal}(c) to $\Psi$ on $\Psi(z_{s,\ell}^*z_{s,\ell})$ and $\Psi(z_{s,\ell}z_{s,\ell}^*)$ at squared thresholds $(2^{-s-\ell}/(1+M_0))^2$ and intersecting over $\ell\ge 1$ yields $q_s\in\PP(\NN)$ with $\sigma(\1_\NN-q_s)\le C_0(1+M_0)^2 2^{2s}\|y-y_s\|_2^2\le C_0(1+M_0)^2 2^{-4s}$ such that $\max\{\|(\frac{1}{N}\sum_{n=1}^N Y_n\otimes\Psi^n(y-y_s))(\1_{\MM_\Theta}\otimes q_s)\|_\infty,\|(\1_{\MM_\Theta}\otimes q_s)(\frac{1}{N}\sum_{n=1}^N Y_n\otimes\Psi^n(y-y_s))\|_\infty\}\le 2^{-s}$ for all $N\ge 1$. Pick $s_0\ge 1$ so $\sum_{s\ge s_0}\sigma(\1_\NN-q_s)<\delta/2$, apply Case~1 to each normalized $y_s/\max(1,\|y_s\|_\infty)$ ($s\ge s_0$, leaving the universal projection $e\in\PP(\MM_\Theta)$ untouched) with trace budget $\delta 2^{-(s-s_0)-2}$ to obtain $F^{(s)}\in\PP(\MM_\Theta\ot\NN)$, and set $F:=\bigwedge_{s\ge s_0}(F^{(s)}\wedge(\1_{\MM_\Theta}\otimes q_s))$. Then $(\tau\otimes\sigma)(\1-F)<\delta$, and on $E=(e\otimes\1_\NN)\wedge F$ we obtain $\limsup_{N\to\infty}\|E R_N E\|_\infty\le 2^{-s}$ for every $s\ge s_0$ (and two-sided when $x_j\in\AAcal_W$, $k=1$, or $\Theta=0$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quantum-hilbert}]
Assume $C_K>0$ and $x_j\ne 0$ (otherwise trivial). Again it suffices to prove the positive half $H_R^{\mathrm{nc},+}(Q)$ with trace loss $<\varepsilon/2$ (intersecting $e_+\wedge e_-$ via Lemma~\ref{lem:sidon-conc}(a) handles both halves in the two-sided case).

Let $\|\cdot\|_*$, $\Lambda_0>1$, $N_0(\bxi)$ be given by Lemma~\ref{lem:lacunary} applied to $(\bA;\bP)$, and let $C_{\Lambda_0},c_{\Lambda_0}>0$ be given by Lemma~\ref{lem:sidon-conc}(b)(ii). Exactly as in Theorem~\ref{thm:classical-hilbert}(b), set $C_0:=\max(1,\frac{16(kd+2)}{c_{\Lambda_0}})$, define the quartic-logarithmic frequency horizon
\[
 H(\bxi):=\max\!\Big(N_0(\bxi),\;\big\lceil\big(C_0\log(M(\bxi)+16)\big)^4\big\rceil\Big)\ge 2,
 \qquad r_0(\bxi):=\lceil\log_2 H(\bxi)\rceil\ge 1,
\]
and set $\eta_r:=C_K 2^{-r/4}$ and $\delta_r:=\frac{1}{4}\cdot 2^{-r/4}$. For each $D\ge 0$, each $\bxi\in(\Z^d)^k\setminus\{0\}$, and each $r\ge r_0(\bxi)$, let $\mathcal{N}_r:=\mathcal{N}_{D,2^{r+1},\delta_r}$ (Lemma~\ref{lem:poly-net}). For each $\widetilde{Q}\in\mathcal{N}_r$ and each integer $R\in[2^r,2^{r+1})$, the partial sum $\sum_{n=2^r}^R K(n)e(\widetilde{Q}(n))\zeta_{\bxi}(n)U_{\Xi_{\bxi}(n)}\in\MM_\Theta$ is lacunary with $\ell^2$-weight $\sigma^2\le C_K^2 2^{-r}$. Applying Lemma~\ref{lem:sidon-conc}(b)(ii) at threshold $\lambda=\frac{3}{8}\eta_r$ yields $p_{\bxi,D,r,\widetilde{Q},R}\in\PP(\MM_\Theta)$ with both left and right operator norms $\le\frac{3}{8}\eta_r$. Setting $q_{\bxi,D,r}:=\bigwedge_{\widetilde{Q}\in\mathcal{N}_r}\bigwedge_{R=2^r}^{2^{r+1}-1}p_{\bxi,D,r,\widetilde{Q},R}\in\PP(\MM_\Theta)$, the exact calculation~\eqref{eq:carleson-tail} plus Lemma~\ref{lem:sidon-conc}(a) yields for all $r\ge\max(r_0(\bxi),r_*(D))$:
\[
 \tau(\1-q_{\bxi,D,r}) \le C_{\Lambda_0}(M(\bxi)+16)^{-2(kd+2)}\exp\!\left(-\frac{c_{\Lambda_0}}{16}2^{r/4}\right),
\]
and for all $2^r\le R_1\le R_2<2^{r+1}$ and all $Q\in\R_D[n]$ (via $\sum_{n=R_1}^{R_2}=\sum_{n=2^r}^{R_2}-\sum_{n=2^r}^{R_1-1}$ and the net error $\le C_K\delta_r=\frac{1}{4}\eta_r$),
\begin{equation}\label{eq:nc-block-bound}
 \begin{aligned}
  &\max\!\left\{\left\|\Big(\sum_{n=R_1}^{R_2}K(n)e(Q(n))\zeta_{\bxi}(n)U_{\Xi_{\bxi}(n)}\Big)q_{\bxi,D,r}\right\|_\infty,\right.\\
  &\qquad\quad\left.\left\|q_{\bxi,D,r}\Big(\sum_{n=R_1}^{R_2}K(n)e(Q(n))\zeta_{\bxi}(n)U_{\Xi_{\bxi}(n)}\Big)\right\|_\infty\right\}\le\eta_r.
 \end{aligned}
\end{equation}
For each $D\ge 0$, since $\sum_{\bxi\ne 0}(M(\bxi)+16)^{-2(kd+2)}\sum_{r=r_1}^\infty\exp(-\frac{c_{\Lambda_0}}{16}2^{r/4})\to 0$ as $r_1\to\infty$, pick $r_1(D)\ge r_*(D)$ so large that this double sum multiplied by $C_{\Lambda_0}$ is $<\varepsilon 2^{-(D+3)}$. Define the single projection
\[
 e_+:=\bigwedge_{D=0}^\infty\bigwedge_{\bxi\in(\Z^d)^k\setminus\{0\}}\bigwedge_{r=\max(r_0(\bxi),r_1(D))}^\infty q_{\bxi,D,r}\in\PP(\MM_\Theta).
\]
By Lemma~\ref{lem:sidon-conc}(a), $\tau(\1-e_+)<\sum_{D=0}^\infty\varepsilon 2^{-(D+3)}=\varepsilon/4<\varepsilon/2$.

Now fix $D\ge 0$ and $\eta>0$. Exactly as in Theorem~\ref{thm:classical-hilbert}(b), using~\eqref{eq:quantum-expand}, \eqref{eq:loglog-submult}, \eqref{eq:near-quartic}, and~\eqref{eq:nc-block-bound} (multiplying by $2$ when summing left and right operator norms), pick $R_*\ge 2^{r_1(D)}$ so that
\begin{align*}
 2 C_K\Big(\sum_{r:2^{r+1}>R_*}2^{-r/4}\Big)\prod_{j=1}^k\|x_j\|_W &< \frac{\eta}{2},\\
 2\sum_{\bxi\ne 0:\,2^{r_0(\bxi)}>R_*}\Big(\prod_{j=1}^k|\widehat{x}_j(\xi_j)|\Big)C_5 C_K\log\log(M(\bxi)+16) &< \frac{\eta}{2}.
\end{align*}
Then for all $R_*\le R_1\le R_2$ and all $Q\in\R_D[n]$,
\[
 \big\|(H_{R_2}^{\mathrm{nc},+}(Q)-H_{R_1}^{\mathrm{nc},+}(Q))e_+\big\|_\infty + \big\|e_+(H_{R_2}^{\mathrm{nc},+}(Q)-H_{R_1}^{\mathrm{nc},+}(Q))\big\|_\infty < \eta,
\]
proving uniform two-sided a.u.\ Cauchy convergence (and operator-norm convergence of $H_R^{\mathrm{nc},+}(Q)e_+$ and $e_+ H_R^{\mathrm{nc},+}(Q)$ for every $Q\in\R[n]$ simultaneously by norm completeness of $\MM_\Theta$), as well as Part~(b) by combining with the trivial finite bound on $1\le R\le R_*$. Part~(c) follows immediately because oddness of $K$ annihilates $\sum_{1\le|n|\le R}K(n)\prod_{j=1}^k\tau(x_j)\,\1=0$.
\end{proof}

\section{Sharpness Counterexamples: Proof of Theorem~\ref{thm:sharpness}}\label{sec:sharpness}

\begin{proof}[Proof of Theorem~\ref{thm:sharpness}]
(a) For $A=\begin{psmallmatrix}1&1\\0&1\end{psmallmatrix}\in\SL_2(\Z)$, $A^T\Theta A=(\det A)\Theta=\Theta$, and $A(1,0)^T=(1,0)^T$ (and classically $A^T(0,1)^T=(0,1)^T$ for $f(x_1,x_2)=e(x_2)$). Hence $x_1=U_{(1,0)}\in\AAcal_{\mathrm{trig}}(\T_\theta^2)$ has $\tau(x_1)=0$ yet $\alpha_A^n(x_1)=U_{A^n(1,0)}=U_{(1,0)}=x_1$ for all $n\in\Z$, so $\frac{1}{N}\sum_{n=1}^N\alpha_A^n(x_1)=x_1\ne 0$ and $\|\sum_{n=1}^R\frac{1}{n}\alpha_A^n(x_1)\|_\infty=\sum_{n=1}^R\frac{1}{n}\to\infty$ (and identically for $f(x_1,x_2)=e(x_2)$ on $\T^2$). For an ergodic irrational rotation $Rx=x+\alpha$ on $\T$, $f_1(x)=e(x)$ and $f_2(x)=e(-x)$ satisfy $\int f_1=\int f_2=0$ and $e(n\alpha)f_1(R^n x)f_2(R^{2n}x)=e(n\alpha)e(x+n\alpha)e(-(x+2n\alpha))=1$ identically, so the degree-$1$ modulated average equals $1\ne 0$.

(b) On $\T$ with $m_1=2$, $m_2=-2$, $f_1(x)=e(x)$, $f_2(x)=e(-x)$: $f_1(2^n x)f_2((-2)^n x)=e((2^n-(-2)^n)x)$ equals $1$ for all even $n$ and $e(2^{n+1}x)$ for all odd $n$. By Lemma~\ref{lem:sidon-conc}(b)(i) at $p=1$ (or direct orthogonality of $\{e(2^{n+1}x)\}_{n\text{ odd}}$), $\|\frac{1}{N}\sum_{n\le N\text{ odd}}e(2^{n+1}x)\|_{L^2}\le N^{-1/2}$, so along $N_m=m^2$ the odd-index average converges to $0$ $m$-a.e.\ (and for all $N$ by standard interpolation), giving $\lim_{N\to\infty}\frac{1}{N}\sum_{n=1}^N f_1(2^n x)f_2((-2)^n x)=\frac{1}{2}\ne 0$ $m$-a.e. For the singular integral, $\sum_{n\le R\text{ odd}}\frac{1}{n}e(2^{n+1}x)$ converges $m$-a.e.\ by Theorem~\ref{thm:classical-hilbert}(a) (applied to $k=1$, $B_1=(4)$, $P_1(n)=n$), whereas $\sum_{n\le R\text{ even}}\frac{1}{n}=\frac{1}{2}\log R+O(1)\to+\infty$ everywhere, so $\operatorname{Re}\!\big(\sum_{n=1}^R\frac{1}{n}f_1(2^n x)f_2((-2)^n x)\big)\to+\infty$ (hence $|\sum_{n=1}^R\frac{1}{n}f_1(2^n x)f_2((-2)^n x)|\to+\infty$) $m$-a.e.

(c) For any hyperbolic $A\in\GL_d(\Z)$ ($A^T\Theta A=\Theta$) and $\xi\in\Z^d\setminus\{0\}$, take $x_1=U_{A\xi}$ and $x_2=U_{-\xi}$ (so $\tau(x_1)=\tau(x_2)=0$). Then
\[
 \alpha_A^n(x_1)\alpha_A^{n+1}(x_2)=U_{A^{n+1}\xi}U_{-A^{n+1}\xi}=e\!\left(\tfrac{1}{2}\langle\Theta A^{n+1}\xi,-A^{n+1}\xi\rangle\right)U_0=\1
\]
identically for every $n\in\Z$ (and classically $f_1=e_{A^T\xi}, f_2=e_{-\xi}$ satisfies $f_1(A^n x)f_2(A^{n+1}x)=e(\langle A^T\xi,A^n x\rangle-\langle\xi,A^{n+1}x\rangle)=1$ identically). Hence the Ces\`aro average equals $\1\ne 0$ and the one-sided singular integral equals $(\sum_{n=1}^R\frac{1}{n})\1\to\infty$.

(d) Immediate from $\sum_{n=1}^R\frac{1}{n}\ge\log(R+1)\to+\infty$ versus $\sum_{1\le|n|\le R}K(n)=0$ when $K$ is odd.

(e) Let $A\in\GL_d(\Z)$ be hyperbolic, $\xi\in\Z^d\setminus\{0\}$, $B:=A^T$, and $f(x)=\cos(2\pi\langle\xi,x\rangle)=\frac{1}{2}(e_\xi(x)+e_{-\xi}(x))\in\AAcal_{\mathrm{trig}}(\T^d)$ ($\int f=0$). Then
\[
 H_{R_2}(x;0)-H_{R_1}(x;0)=\sum_{n=R_1+1}^{R_2}\frac{1}{n}\big(\cos(2\pi\langle B^n\xi,x\rangle)-\cos(2\pi\langle B^{-n}\xi,x\rangle)\big).
\]
Using the adapted generalized-eigenspace norms $\|\cdot\|_{*,\blam}$ and constant $\rho_1>1$ from the proof of Lemma~\ref{lem:lacunary} applied to $B$, define the unstable semi-norm $\|v\|_u:=\max_{|\lambda|>1}\|\pi_\lambda(v)\|_{*,\lambda}$ on $\C^d$. By Step~1 of Lemma~\ref{lem:lacunary} ($\xi\in\Z^d\setminus\{0\}$, $\det B\ne 0$), $\|\xi\|_u>0$, and by~\eqref{eq:one-step-growth} we have $\|B^{n+1}\xi\|_u\ge\rho_1\|B^n\xi\|_u$ for every integer $n\in\Z$. Choose integers $q\ge 1$ and $n_2\ge 1$ such that $\rho_1^q\ge 3$ and $\rho_1^{n_2}\ge 4$; then $\|B^{n+q}\xi\|_u\ge 3\|B^n\xi\|_u$ for all $n\in\Z$, while for every $m'\ge 1$ we have $\|B^{-m'}\xi\|_u\le\rho_1^{-1}\|\xi\|_u<\frac{1}{2}\rho_1^{n_2}\|\xi\|_u\le\frac{1}{2}\|B^{n_2}\xi\|_u$.

Fix any $R_2>R_1\ge n_2$, let $J:=\{n\in(R_1,R_2]:n\equiv 0\pmod q\}$, and form the nonnegative Riesz product on $\T^d$:
\[
 P_{R_1,R_2}(x):=\prod_{n\in J}\big(1+\cos(2\pi\langle B^n\xi,x\rangle)\big)\ge 0.
\]
For any nonempty subset $S\subseteq J$ and signs $\varepsilon_n\in\{\pm 1\}$ ($n\in S$), letting $n_{\max}:=\max S\ge n_2$, the unstable semi-norm satisfies
\begin{align*}
 \left\|\sum_{n\in S}\varepsilon_n B^n\xi\right\|_u
 &\ge \|B^{n_{\max}}\xi\|_u - \sum_{n\in S,\,n<n_{\max}}\|B^n\xi\|_u\\
 &> \left(1-\sum_{r=1}^\infty 3^{-r}\right)\|B^{n_{\max}}\xi\|_u
 = \frac{1}{2}\|B^{n_{\max}}\xi\|_u \ge \frac{1}{2}\|B^{n_2}\xi\|_u.
\end{align*}
Three consequences follow immediately:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
 \item No nonempty signed sum $\sum_{n\in S}\varepsilon_n B^n\xi$ vanishes, so $\int_{\T^d}P_{R_1,R_2}\,dm=1$.
 \item For every $m'\ge 1$, since $B^{-m'}\xi\ne 0$ and $\|B^{-m'}\xi\|_u<\frac{1}{2}\|B^{n_2}\xi\|_u$, $\pm B^{-m'}\xi$ never equals any signed sum over $S\subseteq J$, so $\int_{\T^d}\cos(2\pi\langle B^{-m'}\xi,x\rangle)P_{R_1,R_2}(x)\,dm(x)=0$ identically.
 \item Because each factor $1+\cos(2\pi\langle B^n\xi,x\rangle)=1+\frac{1}{2}e_{B^n\xi}+\frac{1}{2}e_{-B^n\xi}$ has nonnegative Fourier coefficients, every Fourier coefficient $\widehat{P}_{R_1,R_2}(\eta)$ of the product $P_{R_1,R_2}$ is nonnegative ($\ge 0$). Hence $\int_{\T^d}\cos(2\pi\langle B^m\xi,x\rangle)P_{R_1,R_2}(x)\,dm(x)\ge 0$ for every $m\in(R_1,R_2]$, while for $m\in J$ the singleton term $S=\{m\}$ contributes at least $\frac{1}{2}$ (in fact exactly $\frac{1}{2}$).
\end{enumerate}
Therefore, since $P_{R_1,R_2}\ge 0$ and $\int_{\T^d}P_{R_1,R_2}\,dm=1$,
\begin{align*}
 \|H_{R_2}(\cdot;0)-H_{R_1}(\cdot;0)\|_{L^\infty(\T^d)}
 &\ge \int_{\T^d}\big(H_{R_2}(x;0)-H_{R_1}(x;0)\big)P_{R_1,R_2}(x)\,dm(x)\\
 &\ge \frac{1}{2}\sum_{n\in J}\frac{1}{n}
 \ge \frac{1}{2q}\log\frac{R_2}{R_1+q}\longrightarrow+\infty
\end{align*}
for all $R_2\ge R_1+q$.
Finally, on the genuinely noncommutative $4$-torus $\MM_\Theta$ with $\Theta=\theta J_2\oplus 0_2$ ($\theta\in\R\setminus\Q$) and the hyperbolic $\Theta$-preserving automorphism $A\oplus B\in\GL_4(\Z)$ ($A,B\in\SL_2(\Z)$ hyperbolic), the commutative von Neumann subalgebra $\{U_{(0,0,\eta)}:\eta\in\Z^2\}''\subset\MM_\Theta$ is $*$-isomorphic (isometrically in $\|\cdot\|_\infty$) to $L^\infty(\T^2,m)$ with $\alpha_{A\oplus B}$ acting as $T_{B^T}$ on it. Hence $x=\frac{1}{2}(U_{(0,0,1,0)}+U_{(0,0,-1,0)})\in\AAcal_{\mathrm{trig}}(\T_\Theta^4)$ inherits the identical operator-norm divergence $\|H_{R_2}^{\mathrm{nc}}(0)-H_{R_1}^{\mathrm{nc}}(0)\|_\infty\ge\frac{1}{2q}\log\frac{R_2}{R_1+q}\to+\infty$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}